\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Criticality and truncation for planar random-cluster models with light tails},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, long-range percolation, critical point, truncation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\not\leftrightarrow}
\newcommand{\fr}{\phi^0}
\newcommand{\wi}{\phi^1}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}

\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\cX}{\mathcal{X}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{Criticality and truncation for planar random-cluster models with light tails}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25645115}}
\begin{document}
\maketitle

\begin{abstract}
Consider the random-cluster model on \(\Z^2\) with \(1\le q<2\).
Suppose that the coupling at displacement \(v\ne0\) is comparable to
\(\exp(-\|v\|)\) for some norm. If the wired measure percolates, one
can decrease the inverse temperature and remove all sufficiently long
edges while retaining percolation in the free measure. In particular
neither critical measure percolates, the two agree at criticality, and
the critical points of the finite truncations converge to the original
one. We may keep the exponential upper bound and multiply the lower
bound by a nonnegative factor \(b_{|v|}\) with \(b_1>0\) and
\(\sum_j b_j=\infty\), where \(|v|\) is the maximum norm. The result
also holds for superexponential tails with positive nearest-neighbour
couplings. For a norm with Lipschitz gradient on its unit sphere,
we can also allow a polynomial divisor of degree at most \(3/2\)
in the exponential decay. To join paths whose edges cross far from any common vertex,
we sum over chains close to a line segment. The gain from the choice of
chain also lets us replace long jumps across a prescribed boundary arc
by short exits.
\end{abstract}

\section{Percolation after truncation}

Take symmetric translation-invariant couplings \(J:\Z^2\to[0,\infty)\)
with \(J(0)=0\), \(\sum_vJ(v)<\infty\) and \(J(e_1),J(e_2)>0\).
Write \(|v|\) for the maximum norm. At inverse temperature \(\beta>0\)
the edge \(xy\) has weight \(w(x-y)=e^{\beta J(x-y)}-1\).
Let \(\theta^0(\beta;J)\) and \(\theta^1(\beta;J)\) be the probabilities
that the origin belongs to an infinite cluster under the free and wired
random-cluster measures, respectively. We usually suppress \(J\), and
sometimes also \(\beta\). Set
\[
 \beta_c(J)=\inf\{\beta>0:\theta^1(\beta;J)>0\},\qquad
 J_L(v)=J(v)\1_{\{|v|\le L\}}.
\]
The question is whether the occurrence of percolation at a given
parameter can be detected in a finite truncation, even when we do
not know that the parameter is strictly supercritical.

\begin{theorem}\label{th:main}
Let \(1\le q<2\). Assume one of the following.
\begin{enumerate}
\item There are a norm \(\|\cdot\|\) on \(\R^2\), constants \(a,A>0\),
and numbers \(b_j\ge0\) with \(b_1>0\) and \(\sum_{j\ge1} b_j=\infty\)
such that
\[
  a b_{|v|}e^{-\|v\|}\le J(v)\le A e^{-\|v\|}
  \qquad(v\ne0).
\]
\item For every \(s>0\) we have \(\sup_v J(v)e^{s|v|}<\infty\).
\end{enumerate}
If \(\theta^1(\beta;J)>0\), then for some
\(0<\beta'<\beta\) and some finite \(L\),
\(\theta^0(\beta';J_L)>0\).
Consequently at \(\beta_c(J)\) the free and wired measures agree and
have no infinite cluster. Moreover \(\beta_c(J_L)\downarrow\beta_c(J)\)
as \(L\to\infty\).
\end{theorem}

The first hypothesis allows \(b_j=1\), \(b_j=1/j\), or even
\(b_j=1/(j\log(j+1))\). No lattice symmetry beyond \(J(v)=J(-v)\)
is required. The proof changes the measure itself when it removes long
edges. Merely finding a percolating subgraph made of short edges in a
sample from the original measure would leave the effect of long edges
on the law of the short ones.

There is a second class of examples. Suppose that \(J(v)\) is
comparable to \((1+|v|)^{-p}\exp(-\|v\|)\) with \(p>1\).
Theorem~\ref{th:strip} gives the same conclusions provided the sum
of \(J(v)e^{t\cdot v}\) diverges for every \(t\) on the dual unit
sphere. This includes \(1<p\le3/2\) for norms of class \(C^{1,1}\)
off the origin. Here a chain confined to the rectangle spanned by its
endpoints might have too few choices. We give it room to move
transversely and change how we join the two paths.

\subsection{Relation to previous work}

For independent bonds, Meester and Steif \cite[Theorem~1.1 and Corollary~1.2]{MS}
studied finite truncations under a condition on the radial tail,
with the nearest-neighbour probability as parameter.
B\"aumler \cite[Theorems~1.3 and~1.6]{Baumler}
proved supercritical truncation and continuity of the critical intensity
for a class of kernels with the symmetries of the lattice. M\"onch
\cite[Theorem~A and Corollary~A.1]{Monch} obtained supercritical truncation
on transitive graphs of superlinear growth and continuity in \(\ell^1\)
for summable interactions of connected support on \(\Z^d\), \(d\ge2\).
Demin \cite[Theorem~1.1 and Corollary~1.3]{Demin} obtained strict truncation
on quasi-transitive graphs under a growth condition. In our setting
the nearest-neighbour bonds already give quadratic growth, so his
results cover the main theorem for \(q=1\).

For \(1<q<2\), Wu and Yang \cite[Theorem~1.1]{WY} proved critical
nonpercolation for the nearest-neighbour model on \(\Z^d\), \(d\ge3\).
Their separation and wiring inequalities
\cite[Theorem~1.2 and Lemma~2.1]{WY} apply on finite graphs with
arbitrary edge parameters. The comparison in
\cite[Theorem~1 and Corollary~2]{FW} applies even when a vertex
has infinitely many neighbours. For connected translation-invariant
models of finite range on \(\Z^2\), \cite[Corollary~3(i) and Theorem~21]{Finite}
already gives critical nonpercolation and percolation in the free
measure at a smaller parameter whenever the wired measure percolates.
Here we allow unbounded edge lengths and obtain free percolation at
a smaller parameter after cutting off the interaction at finite range.

Gluing paths whose projections intersect goes back to the work on
Bernoulli percolation in slabs \cite{DST,NTW}. Manolescu and Raoufi
\cite[Lemma~3.1(ii)]{MR} gave a power bound for the random-cluster
model on slabs. We follow the finite-range argument of
\cite[Lemma~5 and Section~5]{Finite}. For long-range independent
bonds on \(\Z^2\), Angel, de la Riva, Panagiotis and Shi
\cite[Theorem~1.1 and Lemma~2.5]{ADPS} proved critical nonpercolation
by gluing for interactions comparable to a Euclidean exponential,
assuming reflection and quarter-turn symmetries.
The independent case with an exponential upper bound, positive
nearest-neighbour interactions and the symmetries of the lattice
was treated in \cite[Corollary~1.3]{PeiLR} in every dimension \(d\ge2\).

For summable interactions the comparison of \cite{FW} gives
\[
 \theta^0\ge\bigl((2-q)/500\bigr)^2\theta^1,
 \qquad \theta^0=0\ \Longrightarrow\ \fr=\wi .
\]
We must still show that percolation persists when we lower \(\beta\).
An exterior configuration can wire together many widely separated
vertices of a box. We therefore need estimates uniform in this wiring.

Two edges of length \(l\) may cross with every pair of endpoints at
distance of order \(l\). Forcing an open bond between two such endpoints
may cost an arbitrarily large factor. Instead, we compare a long edge
with the sum over paths that detour through a specified lattice point
near it. A second comparison counts the ways to connect that point to
the other path. The idea of summing over many paths in a tube to gain
an exponential factor appears in the study of saturation of the inverse
correlation length \cite{AIOV,AOV}. Here we need paths for every pair
of endpoints, including pairs on a side of a rectangle. A renewal
argument along a rounded segment supplies them.

\subsection{The chain condition}

Put \(\varsigma=\sum_v w(v)\) and
\(\lambda_0=(8q e^{\varsigma})^{-1}\).
For \(x\ne y\), a chain from \(x\) to \(y\) is a sequence
\(c=(z_0=x,\dots,z_k=y)\) of distinct lattice sites.
Its weight is
\(\Lambda_\lambda(c)=\prod_{i=1}^k\lambda w(z_i-z_{i-1})\).
Call it narrow if every vertex lies in the smallest closed coordinate
rectangle containing \(x,y\) and is at distance at most one from the
segment \([x,y]\). Distances, unless specified otherwise, use the
maximum norm. At fixed \(\beta\) consider the following condition.
\begin{description}
\item[(E)] For some norm \(\|\cdot\|\) and constants \(A,h>0\),
\(0<\eta\le1/4\), we have \(J(v)\le A e^{-\|v\|}\) for every \(v\) and
\[
 \sum_{c:x\to y\ {\rm narrow}}\Lambda_{\lambda_0}(c)
 \ \ge\ h e^{-(1-2\eta)\|x-y\|}\qquad(x\ne y).
\]
\end{description}

\begin{theorem}\label{th:trunc}
Let \(1\le q<2\). If \textup{(E)} holds at \(\beta>0\) and
\(\theta^1(\beta;J)>0\), then \(\theta^0(\beta';J_L)>0\)
for some \(0<\beta'<\beta\) and finite \(L\).
\end{theorem}

\begin{lemma}\label{le:renewal}
Either hypothesis of Theorem~\ref{th:main} implies \textup{(E)} at every
\(\beta>0\).
\end{lemma}
\begin{proof}
Let \(m=|y-x|\). Round \(x+i(y-x)/m\) coordinatewise to the nearest
integer, rounding ties up, and denote the result by \(z_i\),
\(0\le i\le m\). A coordinate of maximum displacement moves one step
at a time. The other is monotone with increments of magnitude at most
one. Thus \(|z_j-z_i|=j-i\) for \(j>i\), and every subsequence
including the endpoints gives a distinct narrow chain.

In the first case \(\|z_j-z_i\|\le (j-i)\|y-x\|/m+B\)
for a constant \(B\) depending only on the norm. Set
\(d=a\lambda_0\beta e^{-B}\). Since \(w\ge\beta J\), summing over
compositions of \(m\) gives a lower bound \(e^{-\|y-x\|}F_m\), where
\[
 F_0=1,\qquad F_m=\sum_{j=1}^m d b_j F_{m-j}.
\]
Choose an integer \(k\) with \(\sum_{j=1}^k d b_j>1\) and then
\(t>0\) so small that \(\sum_{j=1}^k d b_je^{-tj}\ge1\).
As \(b_1>0\), the minimum \(h\) of \(F_ie^{-ti}\) over \(0\le i<k\)
is positive. Induction with the first \(k\) terms gives
\(F_m\ge he^{tm}\) for all \(m\). Now take \(\eta\) small enough
that \(2\eta\|v\|\le t|v|\) for all \(v\).

In the second case split each diagonal step into two axial steps in
coordinate order. The path is still monotone in each coordinate.
Each inserted vertex is within distance one of a point on the segment,
by choosing the endpoint of the step with the same rounded minor
coordinate. This path of at most \(2m\) steps has weight at least
\(\delta^{2m}\) for some \(0<\delta<1\) bounded above by both axial
weights \(\lambda_0 w(e_i)\). Take \(\|v\|=B'|v|\) with
\(B'\ge-4\log\delta\) and \(\eta=1/4\). The upper bound holds also for
this choice of norm.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{th:main}]
Summability gives \(\beta_c>0\). Indeed the conditional probability of
opening an edge is at most \(\beta J(v)\), so the probability of a
self-avoiding open path of \(k\) edges from the origin is at most
\((\beta\sum_v J(v))^k\). Open degrees are finite almost surely.
For large \(\beta\) both axial conditional opening probabilities are
bounded below by numbers tending to one. A finite nearest-neighbour
cluster requires a surrounding dual circuit of absent bonds. Summing
the probabilities of those circuits as in the proof of
Lemma~\ref{frpro:cycles} gives \(\beta_c<\infty\).

Apply Theorem~\ref{th:trunc} using Lemma~\ref{le:renewal}.
Percolation at \(\beta_c\) would imply free percolation at a smaller
parameter for an interaction dominated by \(J\), a contradiction.
Equality of the two measures follows from \cite[Corollary~2]{FW}.
For every \(\beta>\beta_c(J)\) the same argument gives
\(\beta_c(J_L)<\beta\) for some \(L\). Monotonicity gives the
asserted convergence.
\end{proof}
\section{Finite graphs and the three estimates}\label{se:set}
Throughout the proof we fix \(\beta\) satisfying (E).
We first state the estimates that will let us build a large block
with high probability of connection, uniformly in the wiring of its
vertices. The first two estimates work for every \(q\ge1\) under (E).
The restriction \(q<2\) enters in Section~\ref{se:two}.

\subsection{Finite laws}\label{ss:model}
For finite \(D\subset\Z^2\) let \(E(D)\) consist of all unordered
pairs of distinct vertices of \(D\). For \(e=xy\) put \(w_e=w(x-y)\).
A boundary condition is any partition \(\xi\) of \(D\). We give
\(\omega\subset E(D)\) probability proportional to
\(q^{k_\xi(\omega)}\prod_{e\in\omega}w_e\), where \(k_\xi\) counts
components after identification within each class of \(\xi\), including
isolated vertices. The free law \(\fr_D\) has singleton classes.
All path and cluster events use actual open edges, before identification.
Conditioning on the edges off \(E(V)\), \(V\subset D\), induces a
partition of \(V\) by exterior connections and the original identifications.
The conditional law inside has the same form with this partition.

Write \(P\) for any such law. For \(e\notin\omega\),
\begin{equation}\label{eq:R}
 q^{-1}w_e\,P(\omega)\ \le\ P(\omega\cup\{e\})\ \le\ w_e\,P(\omega).
\end{equation}
In particular, conditionally on any states off \(e\), its opening
probability lies between
\(\pi_e=w_e/(q+w_e)\) and \(p_e=w_e/(1+w_e)\).
We use positive association and monotonicity in the weights and wiring
\cite{Grimmett,FW}. The infinite-volume free law is the limit along
an exhaustion by finite sets. For the wired limit the omitted vertices
are identified to one vertex, with coupling
\(\sum_{y\notin D}J(x-y)\) to \(x\in D\).

\subsection{Conventions}

For \(a\in\Z^2\) and a real \(u\ge0\) let \(S_u(a)=\{x\in\Z^2:|x-a|\le u\}\) and \(S_u=S_u(0)\). Thus \(S_u=S_{\lfloor u\rfloor}\). Paths are self-avoiding. A path in \(D\) has all its vertices in \(D\), and \(A\conn B\) in \(D\) means that an open path in \(D\) joins \(A\) to \(B\). The polygon of a path is the union of the closed segments between consecutive vertices. A \emph{rectangle} \(\cR\) is a set \([a,a']\times[b,b']\) with integers \(a<a'\), \(b<b'\). By \(C,c>0\) we denote constants that depend only on \(J\), \(\|\cdot\|\), \(q\) and \(\beta\).

If \(\cR\) is a rectangle, \(x\in\cR\) and \(y\notin\cR\) are vertices, then the edge \(xy\) \emph{leaves \(\cR\) at} the last point of the segment from \(x\) to \(y\) that is in \(\cR\). This is a point of \(\partial\cR\).

\subsection{The gluing lemma}\label{ss:glue}

Let \(D\subset\Z^2\) be finite and \(\rho\ge1\), \(M\ge1\). Let \(A_0=S_u(a)\) with \(u\ge0\), \(A_0\subset D_A\subset D\), let \(\cR\) be a rectangle, \(D_B=(\cR\cap\Z^2)\setminus A_0\), \(B_1\subset D_B\), and let \(I\) be a closed subset of \(\partial\cR\). We assume that every vertex at distance at most \(\rho\) from \(D_A\cup D_B\) is in \(D\), and that the distance between \(D_A\) and \(B_1\) is at least \(\rho\).

A \emph{\(B\)-path} is a path in \(D\) whose first vertex is in \(B_1\), whose vertices except the last one are in \(D_B\), whose last vertex is not in \(\cR\cup A_0\), and whose last edge leaves \(\cR\) at a point of \(I\) and has length at most \(M\) in the maximum norm. If the distance between \(D_A\) and \(\partial\cR\) is at least \(\rho\), then we allow all lengths of the last edge and set \(M=1\) in \eqref{eq:glue}.

Let \(\cK(\omega)\) be the set of all edges of all open paths \((x_0,\dots,x_k)\), \(k\ge1\), with \(x_0\in A_0\), \(x_1,\dots,x_k\notin A_0\) and \(x_0,\dots,x_{k-1}\in D_A\). The vertex \(x_0\) is called an exit vertex of \(\omega\). Let \(\cA\) be the event that the polygon of every \(B\)-path, open or not, meets an edge in \(\cK(\omega)\) or a segment \([x_0,a]\) for an exit vertex \(x_0\) of \(\omega\). Let \(\cB\) be the event that there is an open \(B\)-path.

\begin{proposition}\label{pr:glue}
For every partition of \(D\), the associated random-cluster law \(P\)
satisfies the following estimate for every \(\alpha\ge1\), with
\(C,c>0\) independent of the partition and the finite data.
\begin{equation}\label{eq:glue}
\begin{split}
 P\bigl(\cA\cap\cB\cap\{A_0\nconn B_1\text{ in }D\}\bigr)
 \ \le\ &e^{C\alpha}P(\cA^c)+Ce^{CM}\alpha^{-1/2}\\
 &+C|D|^2 e^{-c\rho}.
\end{split}
\end{equation}
\end{proposition}

The event \(\cA\) quantifies over all admissible paths, including
closed ones. This will allow us to remove edges near a selected open
path and charge the resulting configuration to \(\cA^c\). The next
estimate handles the bound on the last edge when the outer boundary
is close to \(D_A\).

\subsection{Exits through an arc}
For a finite \(D\), a rectangle \(\cR\) such that all vertices at distance at most \(\rho\) from \(\cR\) are in \(D\), \(S\subset\cR\cap\Z^2\) and a closed \(I\subset\partial\cR\) let \(\cX_M(S,\cR,I)\) be the event that there is an open path in \(D\) that starts in \(S\), whose vertices except the last one are in \(\cR\), and whose last edge leaves \(\cR\) at a point of \(I\) and has length at most \(M\). Let \(I^+\) be the set of all points of \(\partial\cR\) at distance at most \(2\) from \(I\).

\begin{proposition}\label{pr:exit}
There are \(C,c>0\) such that for every random-cluster measure \(P\) on \((D,E(D))\), with any vertices identified, and all \(M\ge1\)
\[
 P\bigl(\cX_\infty(S,\cR,I)\setminus\cX_M(S,\cR,I^+)\bigr)\ \le\ Ce^{-cM}+C|D|^2e^{-c\rho}.
\]
\end{proposition}

\subsection{Seeds}

Let \(1\le q<2\) and \(\phi^1(0\conn\infty)>0\). For \(u<m/2\), \(a\in\Z^2\) and finite \(D\supset S_m(a)\) let \(\cU_D(a;u,m)\) be the event that all open clusters of the graph induced on \(S_m(a)\) that meet \(S_u(a)\) and \(S_m(a)\setminus S_{m/2}(a)\) are equal, and that no edge in \(E(D)\) from \(S_{m/2}(a)\) to \(D\setminus S_m(a)\) is open. If this event occurs, then all open paths in \(D\) from \(S_u(a)\) to \(D\setminus S_m(a)\) are in one cluster of the graph induced on \(D\), because each of them has a vertex in \(S_m(a)\setminus S_{m/2}(a)\) before it leaves \(S_m(a)\). Lemma~\ref{le:uniq} gives numbers \(m(u)\le m'(u)\) with \(\fr_D(\cU_D(a;u+1,m(u)))\ge1-1/u\) for all finite \(D\supset S_{m'(u)}(a)\). Let \(\cJ_{D,u}(z,z')\) be the event that some open cluster of the graph induced on \(D\) meets \(S_u(z)\) and \(S_u(z')\) and has two vertices at distance larger than \(4m(u)\) from each other.

\begin{proposition}\label{pr:two}
With \(C_5=27704\), for every \(\delta>0\) there are \(u\ge1/\delta\) and infinitely many \(n\) with the following property. Let \(X=4n\), \(Y=n^3\) and \(D=([-4X,4X]\times[-C_5Y,C_5Y])\cap\Z^2\). Then
\[
 \fr_D\bigl(\cJ_{D,u}(0,(X,0))\bigr)\ge1-\delta\qquad\text{and}\qquad\fr_D\bigl(\cJ_{D,u}(0,(0,Y))\bigr)\ge1-\delta .
\]
\end{proposition}

Sections~\ref{se:glue} and~\ref{se:exit} prove the two comparisons.
Section~\ref{se:two} uses them under the free law, first aligning
exits and then constructing the two displacements above.
In Section~\ref{se:ring} we use the displacements to surround a
fixed square by an open walk. The gluing estimate with arbitrary
partitions then joins the long paths leaving the square to that walk.
This gives the uniformity needed in the truncation step.
\section{Gluing by chains}\label{se:glue}

Two open edges can cross far from their endpoints, and even the edge
joining a pair of nearby vertices may have weight zero. We will use
(E) twice. First we join a selected \(B\)-path to a cluster meeting
\(A_0\) by a chain. Then we construct detours through lattice points
near the crossings and reroute the selected path. The first
operation will control the sum over possible positions of the second.
To see why these two estimates suffice, we begin by asking how much
it costs to remove all crossings of the selected path.

Fix the data of Proposition~\ref{pr:glue}, including the partition
defining the finite random-cluster law \(P\). All paths and components
use the actual edges of \(D\). We use \eqref{eq:R} for the masses of
configurations under \(P\). In particular, summing over the possible
subsets of edges restored at \(r\) vertices costs a factor at most
\[
 \prod_{e\text{ incident to these vertices}}(1+w_e)
 \le \exp(r\varsigma).
\]
Write \(L(v)=e^{-\|v\|}\), \(L_1=\sum_{v\in\Z^2}L(v)<\infty\) and
\(b=\max_{|v|\le1}\|v\|\). We have \(w(v)\le b_*L(v)\) for some
\(b_*>0\), since \(w(v)\le\beta e^{\beta\sup J}J(v)\).
We may take \(\rho\ge16\), by increasing the constant in the last term
of \eqref{eq:glue} for smaller \(\rho\).

\subsection{Selection and deletion}

Put
\[
 E'=\cB\cap\{A_0\nconn B_1\text{ in }D\}.
\]
Let \(X\) and \(Y_B\) be the unions of the open components meeting
\(A_0\) and \(B_1\), respectively, so \(X\cap Y_B=\varnothing\) on
\(E'\). Following the path selection in \cite{Finite}, order \(B_1\)
deterministically and give each directed edge of \(D\) an independent
uniform label in \([0,1]\), independently of the configuration.
Use \(P\) and \(\E\) also for the resulting product law and expectation.
In expectations we extend quantities defined on \(E'\) by zero off
that event.
On \(\cB\) let \(\gamma=(\gamma_0,\ldots,\gamma_m)\) be the first open
\(B\)-path, ordering paths first by their start and then by the smaller
outgoing label at the first divergence. Ties have probability zero.
No \(B\)-path is a proper prefix of another, since its last vertex
is outside \(\cR\). We also use \(\gamma\) for its vertex set and
write \(\Pi\) for its polygon.

Two properties of this choice will be useful. Given \(\omega\) and
\(\gamma\), the label of the chosen step at \(\gamma_i\), \(i<m\), is
the minimum among the labels of the steps that can extend the given
prefix to an open \(B\)-path in \(\omega\). Together with the first
possible starting point, these comparisons characterize the choice of
\(\gamma\). They involve disjoint sets of labels at the different
tails. Thus if there are \(r\) possible steps at a tail, any specified
step there outside this list ranks after the chosen step with
probability \(r/(r+1)\ge1/2\), even if its edge is open. Labels with
tails off \(\gamma\) retain their independent uniform laws.

In the changes of configuration below, call the edges open before
the change the old open edges. The second property concerns a path
starting earlier, or following
\(\gamma\) through \(\gamma_i\) and then taking a preferred step.
If it obeys the \(B\)-path rules, it cannot use only old open edges
up to its first visit to \(\gamma\), or its first return after
diverging. Indeed, append the old suffix at that visit. In the
divergence case the return index exceeds \(i\) by self-avoidance.
The first contact rule makes the concatenation simple, and we would
get an earlier open \(B\)-path. A visit at the exterior terminal
must itself use an admissible last edge. This argument also applies
to a prefix that has yet to leave \(\cR\).

On \(E'\) put \(V=\{x\in A_0:[x,a]\cap\Pi\ne\varnothing\}\).
Let \(K\) consist of \(A_0\setminus V\) and the vertices reached from
there by open paths in \(D_A\) whose later vertices are outside
\(A_0\) and whose edge segments all miss \(\Pi\). Thus
\(K\subset X\cap D_A\). Form \(F\) from the following two sets of
edges, whether open or closed.
\begin{enumerate}
\item Take every edge outside \(E(A_0)\) with an endpoint in \(K\)
whose segment meets \(\Pi\).
\item Take every edge from \(V\) to \(D\setminus A_0\).
\end{enumerate}
Write \(W=\sum_{e\in F}w_e\). We claim that
\begin{equation}\label{fgpro:delete}
 P(\cA\cap E'\cap\{W\le\alpha\})\le e^\alpha P(\cA^c).
\end{equation}
Fix the labels and close the edges of \(F\). Since every edge of
\(F\) touches \(X\) and \(\gamma\subset Y_B\), the path \(\gamma\)
remains open and first. Hence \(V\) is unchanged, as is \(K\) since
its defining paths use no edge of \(F\). This recovers \(F\) in the
image. No exit can now start in \(V\). If an open path defining
\(\cK\) has a first edge meeting \(\Pi\), that edge starts in \(K\),
even if it is the last edge and goes outside \(D_A\). It would have
been closed. Thus \(\gamma\) witnesses \(\cA^c\) in the image.
The possible initial configurations differ only by the subset of
\(F\) to restore. By \eqref{eq:R} their total mass is at most the
image mass times \(\prod_{e\in F}(1+w_e)\le e^W\). Integrating over
the labels proves \eqref{fgpro:delete}.

\subsection{Lattice points near crossings}

For points \(x,y\) let \(\operatorname{box}(x,y)\) be their smallest
closed axis-parallel rectangle, allowing degenerate sides. Write
\(\operatorname{box}(f)\) for the box of the endpoints of \(f\).
The lattice set
\[
 U=\{x\in\Z^2:\operatorname{dist}(x,D_A)\le\rho/2\}
\]
is contained in \(D\) and disjoint from \(B_1\). On all of \(E'\)
let \(Z_0\) consist of the distinct lattice points \(z\) for which
some nonfinal edge \(f\) of \(\gamma\) satisfies
\[
 z\in\operatorname{box}(f),\qquad
 \operatorname{dist}(z,f)\le1,\qquad
 \operatorname{box}(f)\cap\Z^2\subset U.
\]
Here the distance to \(f\) is to its segment. For each \(z\) use the
first such edge in path order. For \(z\in U\) define
\[
 t_X(z)=
 \sum_{\substack{k\in X\cap D_A\\ |z-k|\le\rho/8}} L(z-k)
 \le L_1,\qquad
 T_*=\sum_{z\in Z_0}t_X(z).
\]
Our probabilistic estimate will be \(\E[\1_{E'} T_*]\le C\).
We first relate this quantity to \(W\).

Let \(H\) require every open edge outside \(E(A_0)\) whose segment
meets the closed real \(\rho/8\)-neighborhood of \(D_A\) to have
length at most \(\rho/16\) in maximum norm.
\begin{lemma}\label{fgpro:geometry}
On \(E'\cap H\),
\[
 W\le C(T_*+1+M)^2+C|D|^2 e^{-c\rho}.
\]
\end{lemma}

\begin{proof}
When the last edge has a length bound \(M\), let \(Z_1\) consist of
the lattice points in its box within distance \(1\) of its segment.
Covering the segment by at most \(1+\lceil M\rceil\) balls of radius
one gives \(|Z_1|\le C(1+M)\), even counting points outside \(D\).
In the separated case with no length bound set \(Z_1=\varnothing\)
and \(M=1\).

Consider an edge \(ky\) of the first set defining \(F\), with \(k\in K\).
All pairs with \(|k-y|>\rho/16\) together contribute at most
\(C|D|^2 e^{-c\rho}\) by the upper bound on \(w\) and equivalence of
norms. Otherwise choose an intersection \(p\) with an edge \(f\) of
\(\gamma\). Since \(|p-k|\le\rho/16\), the event \(H\) bounds the
diameter of \(\operatorname{box}(f)\) by \(\rho/16\). The entire box
is therefore within \(\rho/8\) of \(k\). An unrestricted final edge
is impossible here, since its exit point on \(\partial\cR\) would
also be that close to \(D_A\).

Round \(p\) coordinatewise to a nearest lattice point \(z\). It stays
in the box by integrality of its sides, so \(z\in Z_0\cup Z_1\)
and \(|z-k|\le\rho/8\). Additivity of the decay norm along the segment
\([k,y]\) gives
\[
 \|k-z\|+\|z-y\|\le\|k-y\|+2b|z-p|,
 \qquad
 w_{ky}\le b_* e^b L(k-z)L(z-y).
\]
Assign just one \(z\) to each pair. For fixed \(k,z\), summing over
\(y\) costs at most \(C L(k-z)L_1\). The sum in \(k\) is controlled
by \(t_X(z)\) for \(z\in Z_0\) and by \(L_1\) for the other marks.
Thus the short edges of the first set cost at most \(C(T_*+1+M)\).

It remains to count the possible radial segments, since the second
set costs at most \(\varsigma |V|\). Put
\[
 N=|(Z_0\cup Z_1)\cap A_0|\le T_*+C(1+M),
\]
using \(k=z\) and \(L(0)=1\) for \(z\in Z_0\cap A_0\).
We show that \(|V|\le C N^2\). Translate \(a\) to \(0\) and intersect
each edge of \(\gamma\) with the real square \([-u,u]^2\).
The endpoints of the edge are outside this square. Every point in
the square is within \(1/2\) of \(A_0\subset D_A\). Hence for each
nonempty intersection \(H\) puts the whole edge box within
\(1/2+\rho/16\le\rho/8\) of \(D_A\), again excluding an unrestricted
final edge. All nearest coordinate roundings along the resulting
chord belong to the square and the edge box, and are counted in \(N\).

If there is a chord, even a single point, then \(N\ge1\).
Projecting it onto a coordinate of largest span gives an interval
covered by the unit intervals about the projected roundings. Thus
each chord has maximum-norm length at most \(N+1\). When \(u\le
2(N+1)\), counting the whole square suffices, including for \(u=0\).
Otherwise no chord joins opposite sides or runs along a side, since
an edge with exterior endpoints running along a side would cover that
whole side. Each chord joins adjacent sides or touches a corner, so
lies within \(N+1\) of a corner. If \([0,x]\) meets such a chord,
both coordinates of \(x\) extend at least as far towards that corner
as those of the intersection point. Four corner squares of side
\(N+1\) therefore cover \(V\). With no chord \(V\) is empty.
This proves the count and the lemma.
\end{proof}

\subsection{Joining the selected path to the seed}

We now work on \(E'\) without imposing \(H\). Set
\(\lambda=\lambda_0=1/(8q e^{\varsigma})\). Extend \(\Lambda_\nu\)
to walks, counting a factor \(\nu w_e\) for each traversal and giving
the empty walk weight one. Write \(\ell(p)\) for the number of steps
of a walk \(p\). Since every narrow chain stays in its endpoint box,
(E) gives, with \(0<a_*\le1\),
\begin{equation}\label{fgpro:box}
 \sum_{\substack{p:x\to y\ \mathrm{simple}\\
                   p\subset\operatorname{box}(x,y)}}
      \Lambda_\lambda(p)\ge a_* L(x-y).
\end{equation}
Indeed \(e^{-(1-2\eta)\|x-y\|}\ge L(x-y)\), and we include the empty
walk for \(x=y\). We omit walks of zero weight throughout.

For \(x,y\in U\) let \(R_\nu(x,y)\) be the sum of \(\Lambda_\nu(p)\)
over walks in \(U\) from \(x\) to \(y\), allowing repeated vertices.
For \(\nu\varsigma<1\) its row and column sums are at most
\(A_\nu=(1-\nu\varsigma)^{-1}\). With an extra factor \(\ell(p)\)
the bound is \(\mu_\nu=\nu\varsigma/(1-\nu\varsigma)^2\).
Indeed the sum at length \(j\) from a fixed start or to a fixed end
is at most \((\nu\varsigma)^j\) by summing one step at a time.
We have \(4\lambda\varsigma\le 1/(2e)\) and \(A_{2\lambda}\le2\).
Concatenating two walks, each resulting walk of length \(j\) has
\(j+1\le2^j\) possible splits, including repeated visits. Hence
\begin{equation}\label{fgpro:split}
 \sum_{z\in U}R_\lambda(x,z)R_\lambda(z,y)
 \le R_{2\lambda}(x,y).
\end{equation}
For the pairs in \(t_X(z)\) the box of \(z,k\) lies within
\(\rho/8\) of \(k\in D_A\). Its lattice points belong to \(U\), so
\eqref{fgpro:box} gives
\begin{equation}\label{fgpro:tx}
 t_X(z)\le a_*^{-1}\sum_{k\in X\cap U}R_\lambda(z,k).
\end{equation}

\begin{lemma}\label{fgpro:links}
Define on \(E'\)
\[
 Y_*=\sum_{v\in\gamma\cap U}\sum_{k\in X\cap U} R_{2\lambda}(v,k).
\]
Then \(\E[\1_{E'}Y_*]\le C\).
\end{lemma}

\begin{proof}
Call a simple path of positive weight in \(U\) from
\(v\in\gamma\) to \(k\in X\) a link if its inner vertices avoid
\(\gamma\cup X\). Its edges need not be open. Write
\(B_*=\sum_{p\text{ link}}\Lambda_{4\lambda}(p)\).
It suffices to control \(B_*\). Indeed, in a walk counted by \(Y_*\)
stop at the first visit to \(X\) and go back to the last preceding
visit to \(\gamma\). In this middle portion take the step after the
last occurrence of its initial vertex, then the step after the last
occurrence of the next retained vertex, continuing to the endpoint.
These indices increase strictly and no retained vertex can recur.
This gives a link \(p\), with one possibly empty closed walk removed
at each retained vertex. The link, these closed walks and the two
outer pieces recover the original walk. For a link of length \(n\)
the removed walks cost at most \(A_{2\lambda}^{n+1}\), and the outer
pieces with unrestricted ends cost at most \(A_{2\lambda}^2\).
By nonnegativity we can drop all compatibility requirements in these
upper bounds. Thus
\[
 Y_*\le A_{2\lambda}^3\sum_{p\text{ link}}
             \Lambda_{2\lambda A_{2\lambda}}(p)
       \le A_{2\lambda}^3 B_* .
\]

Fix a link \(p\) of length \(n\ge1\). Unless \(v\) is terminal,
require its first step to rank after the selected step out of \(v\).
The two steps differ. Given \(\omega,\gamma\) the requirement holds
with probability at least \(1/2\), since an alternative viable step
automatically follows the chosen one and the other steps have the
label bound above. Keeping the labels fixed, open \(p\) and close
all other edges incident to its inner vertices. Denote the image by
\(\sigma\).

The path \(\gamma\) stays open and first. An earlier path would have
to use a link edge. It cannot take its first such step from an inner
vertex, since these vertices avoid \(B_1\) and have no other open
edges. It cannot take it from \(k\), since the old approach would
join \(B_1\) to \(X\). It must therefore reach \(v\) along old edges.
An earlier start or an earlier preferred divergence is excluded by
the first return argument. An immediate divergence at \(v\) is
excluded by the label requirement or by termination. This reasoning
does not require \(p\) to stay in \(\cR\).

In \(\sigma\) take a simple open path from a vertex of \(\gamma\)
to \(A_0\) avoiding every other vertex of \(\gamma\). One exists
by following the link and then a path inside \(X\), which was left
intact. Any such path uses a link edge by the original disconnection.
Its first use must again be from \(v\), so it starts there.
The inner vertices have degree two and avoid \(A_0\), forcing all
\(n\) steps. Thus, given \(n\), any deterministic choice of this
open path recovers \(p\).

Delete \(p\) from \(\sigma\). If \(n=1\) its edge was originally
closed. Otherwise every edge of \(p\) touches an inner vertex, so
restoring a subset of the edges at the \(n-1\) inner vertices accounts
for all initial configurations, including previously open steps of
\(p\). By \eqref{eq:R} the deletions cost at most
\(q^n/\prod_{e\in p}w_e\). For fixed labels, \(n\) and image, the sum
of the initial masses times \(\Lambda_{4\lambda}(p)\) is consequently
at most
\[
 P(\sigma)(4\lambda q)^n e^{(n-1)\varsigma}.
\]
Sum over images and \(n\), then integrate over the labels. The
conditional probability of the label requirement allows a factor
two, giving
\[
 \E[\1_{E'}B_*]\le
 2e^{-\varsigma}\sum_{n\ge1}(4\lambda q e^{\varsigma})^n
 =2e^{-\varsigma}.
\]
This proves the lemma.
\end{proof}

\subsection{A detour through a marked point}

\begin{lemma}\label{fgpro:detours}
We have \(\E[\1_{E'}T_*]\le C\).
\end{lemma}

\begin{proof}
By \eqref{fgpro:tx}, the points of \(Z_0\) on \(\gamma\) contribute
at most \(Y_*/a_*\) to \(T_*\). For each \(z\in Z_0\setminus\gamma\)
let \(f=gg'\) be its chosen edge oriented along \(\gamma\).
Almost surely \(w_f>0\) since \(f\) is open. Consider the family
\(\cP_z\) of paths \(p\) obtained by concatenating two positive-weight
chains, one from \(g\) to \(z\) in \(\operatorname{box}(g,z)\) and
one from \(z\) to \(g'\) in \(\operatorname{box}(z,g')\). The boxes
meet only at \(z\), coordinate by coordinate, since
\(z\in\operatorname{box}(f)\). Thus \(p\) is simple, avoids the edge
\(f\) and has a unique split at \(z\). It lies in \(\cR\cap U\)
because \(f\) is nonfinal and its lattice box is contained in \(U\).

Taking a point on \(f\) within distance one of \(z\) gives
\(\|g-z\|+\|z-g'\|\le\|g-g'\|+2b\).
Applying \eqref{fgpro:box} to both parts gives
\[
 \sum_{p\in\cP_z}\Lambda_\lambda(p)
 \ge a_*^2 L(g-z)L(z-g')
 \ge \frac{a_*^2 e^{-2b}}{b_*}w_f.
\]
It therefore suffices to prove
\begin{equation}\label{fgpro:marked}
 \E\left[\1_{E'}\sum_{z\in Z_0\setminus\gamma}
          \sum_{p\in\cP_z}t_X(z)\frac{\Lambda_\lambda(p)}{w_f}
     \right]\le C.
\end{equation}
The full detour can visit \(\gamma\) several times. We may need to
open only a part of it, and \(z\) may lie on a discarded part.

\paragraph{Choosing the part to open.}
Let \(\gamma^-\) end at \(g\) and \(\gamma^+\) start at \(g'\),
so these are the two pieces of \(\gamma\) separated by \(f\).
Stop \(p\) at its first vertex \(t_0\) on \(\gamma^+\) and take
\(s\) to be its last visit to \(\gamma^-\) before this stop.
Write \(d_0\) for the portion from \(s\) to \(t_0\). Both visits
exist by the endpoints of \(p\). If \(f=\gamma_j\gamma_{j+1}\),
then \(s=\gamma_i\), \(t_0=\gamma_k\) with
\[
 1\le i\le j<j+1\le k<m.
\]
Indeed \(U\) misses \(B_1\) and \(p\) cannot visit the exterior
terminal. The interior of \(d_0\) avoids \(\gamma\).
Let \(h=\gamma_{i-1}\). The choice of the portion \(d\) to open
depends on how \(d_0\) meets the seed clusters.
\begin{enumerate}
\item[(i)] If \(d_0\) avoids \(X\), take \(d=d_0\).
\item[(ii)] If \(d_0\) meets \(X\) but misses \(A_0\), take \(d=d_0\).
Choose deterministically an old simple open path from \(A_0\) to
\(d\), stopping it at its first vertex \(x_*\) on \(d\).
It lies in \(X\), so \(x_*\) is internal to \(d\).
Call its predecessor \(y_*\). Require the forward step of \(d\)
at \(x_*\) to rank before the step to \(y_*\).
Given \(\omega,\gamma\), the mark, detour and branch can all be
specified without further label information. Since \(x_*\) is off
\(\gamma\), the test has conditional probability \(1/2\).
\item[(iii)] If \(d_0\) meets \(A_0\), take \(d\) only up to and
including its first vertex in \(A_0\).
\end{enumerate}
Let \(t\) be the last vertex of \(d\), and \(n=\ell(d)\ge1\).
Close \(f\), even if it is far from \(s\). At the \(n\) vertices
of \(d\) other than \(t\), close every incident edge except the
edges of \(d\), the edge \(hs\), and in (ii) the edge \(y_*x_*\).
Open \(d\) and call the result \(\sigma\). These \(n\) vertices
are in \(U\setminus A_0\). The old prefix through \(s\) survives
and in (i) and (ii) so does the old suffix from \(t=t_0\), including
its last edge. In fact \(f\) lies between \(s\) and \(t_0\) on
\(\gamma\), and the inner vertices of \(d\) are off \(\gamma\).
The branch in (ii) survives because it meets \(d\) only at \(x_*\)
and lies in \(X\), disjoint from \(Y_B\).

\paragraph{Finding the detour in the image.}
In (i) and (ii) select the first open \(B\)-path \(\Gamma\) in
\(\sigma\) with the same labels. In (iii) enlarge the family before
selecting \(\Gamma\) by allowing also paths from \(B_1\) with all
vertices except the last in \(D_B\) and the last in \(A_0\).
No member is a proper prefix of another, and there was no old open
path of the added type. In each case the old prefix through \(s\),
followed by \(d\) and in (i) and (ii) by the old suffix from \(t\),
is a valid open candidate. The pieces have disjoint interiors, and
all vertices before termination are in \(D_B\).

We claim that \(\Gamma\) agrees with this candidate through \(t\).
Any path beating it before reaching \(s\) would have to use an edge
of \(d\), by the old minimality and disconnection. Its approach to
the first such step uses old edges only. It cannot start at an inner
vertex of \(d\), or enter one except possibly through \(y_*\) in
(ii), impossible since \(y_*\in X\). Nor can it first reach \(t\)
by old edges in (iii). Thus the first step on \(d\) would start at
\(s\) or, in (i) and (ii), at \(t_0\). Both are on \(\gamma\) and
neither precedes \(s\). A better start or an earlier preferred
divergence would contradict the first return property, since the
approach up to that contact satisfies the old prefix rules.
At \(s\) the predecessor \(h\) is already visited, leaving only the
first step of \(d\). The subsequent steps through \(t\) are forced
except at \(x_*\) in (ii), where the preferred forward step has a
viable continuation by our candidate. This proves the claim,
including when \(n=1\). We need no agreement beyond \(t\).

In (ii) we can also find \(x_*\) from \(\Gamma\) and \(\sigma\).
It is the unique vertex of \(\Gamma\) with an open path to \(A_0\)
avoiding all other vertices of \(\Gamma\). Indeed, such a path cannot
use an edge of \(d\) and hence uses only old edges. Its initial
vertex belongs to the old \(X\). The prefix through \(s\) and the
portion from \(t\) on lie in the old \(Y_B\), since simplicity
prevents the suffix from using any further edge of \(d\). Of the
inner vertices of \(d\) only \(x_*\) has an open edge off the path.
Conversely the retained branch to \(x_*\) misses all other vertices
of \(\Gamma\) by its first hit of \(d\) and the disjointness of
\(X,Y_B\). The third open neighbor of \(x_*\) gives \(y_*\).

\paragraph{Recovering the initial configurations.}
Fix the labels, image and case. Specify an \(n\)-edge segment \(d\)
of \(\Gamma\), which also gives its predecessor \(h\) whenever the
placement is possible. Write \(p=p_- d p_+\), allowing either
unused piece to be empty. In (iii) the unused part of \(d_0\) is
included in \(p_+\). Given \(p_-,p_+\) and \(z\), the endpoints
of \(p\) determine \(f\) and the marked point gives the split of
\(p\) into the two chains. These data suffice. Indeed, once a
configuration is recovered, the labels determine its \(\gamma\),
each mark has one prescribed \(f\), and the branch in (ii) is
chosen deterministically.

Delete \(d\) from \(\sigma\), restore \(f\) and restore a subset of
the edges incident to the \(n\) vertices at which we closed edges,
excluding \(f\) and the retained edges \(hs\) and, in (ii), \(y_*x_*\).
Every edge of \(d\) touches one of those \(n\) vertices, so these
choices include all possibilities for previously open steps of \(d\).
The edge \(f\) is distinct from them and from the retained edges.
By \eqref{eq:R}, for these fixed data the total mass of the initial
configurations is bounded by
\[
 P(\sigma)\, \frac{w_f(q e^{\varsigma})^n}
                        {\prod_{e\in d}w_e}.
\]
Multiplying by \(\Lambda_\lambda(p)/w_f\) in \eqref{fgpro:marked}
leaves the bound
\begin{equation}\label{fgpro:inverse}
 P(\sigma)\,8^{-n}\Lambda_\lambda(p_-)\Lambda_\lambda(p_+).
\end{equation}
We still have to sum over the data with the factor \(t_X(z)\).

\paragraph{Counting placements.}
In (ii) there are at most \(n+1\) placements of \(d\) since it
contains the recovered \(x_*\). In (iii) there is just one possible
placement since \(\Gamma\) ends at \(t\). For each placement there
are at most \(\ell(p_-)+n+\ell(p_+)+1\) choices of the mark.
Sum over arbitrary walks in \(U\) ending at \(s\) for \(p_-\) and
starting at \(t\) for \(p_+\). By the row, column and first moment
bounds, the sum of \(\Lambda_\lambda(p_-)\Lambda_\lambda(p_+)\)
with this multiplicity is at most
\[
 (n+1)A_\lambda^2+2A_\lambda\mu_\lambda.
\]
Using \(t_X(z)\le L_1\), we obtain at most
\(C P(\sigma)(n+1)^2 8^{-n}\) in each case. This is summable in
\(n\) and the images, and integrating over the labels costs a
factor two in (ii).

In (i) we have no fixed point of \(\Gamma\) to locate \(d\).
Here \(X\) is unchanged. No old open edge meeting \(X\) was removed
and no inserted edge meets \(X\), so \(\sigma\in E'\). We bound
the sum of \(\Lambda_\lambda(p_-)\Lambda_\lambda(p_+)t_X(z)\)
over \emph{all} placements for fixed \(n,\sigma\) and labels by
using \(Y_*\) of the image.

If \(z\) is on \(d\), the unused pieces cost at most \(A_\lambda^2\)
per placement. Each \(z\in\Gamma\cap U\) occurs in at most \(n+1\)
placements. By \eqref{fgpro:tx} their total contribution is at most
\((n+1)A_\lambda^2 Y_*(\sigma)/a_*\).
If \(z\) is strictly before \(d\), split \(p_-\) at \(z\).
The part ending at \(z\) and all of \(p_+\) cost at most
\(A_\lambda^2\). The part from \(z\) to \(s\) costs at most
\(R_\lambda(s,z)\) by symmetry. For a fixed \(s\) there is at most
one placement, and \eqref{fgpro:tx} and \eqref{fgpro:split} give
\[
 A_\lambda^2\sum_{z\in U}R_\lambda(s,z)t_X(z)
 \le \frac{A_\lambda^2}{a_*}
             \sum_{k\in X\cap U}R_{2\lambda}(s,k).
\]
Summing over \(s\in\Gamma\cap U\) gives at most
\(A_\lambda^2Y_*(\sigma)/a_*\). For \(z\) strictly after \(d\),
split \(p_+\) at \(z\). All of \(p_-\) and the part starting
at \(z\) cost at most \(A_\lambda^2\), leaving \(R_\lambda(t,z)\).
Now \(t\) determines the placement, giving the same bound after
summation over \(t\in\Gamma\cap U\).

Thus by \eqref{fgpro:inverse}, summing over images and integrating
over the labels in (i) costs at most
\[
 C\sum_{n\ge1}(n+3)8^{-n}\E[\1_{E'}Y_*],
\]
which is bounded by Lemma~\ref{fgpro:links}. This proves
\eqref{fgpro:marked} and hence the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:glue}]
Write \(\Delta=C|D|^2 e^{-c\rho}\) for the remainder in
Lemma~\ref{fgpro:geometry}. On \(E'\cap H\), if \(W>\alpha\) then
either \(T_*+1+M>\sqrt{\alpha/(2C)}\) or \(\Delta>\alpha/2\).
Markov's inequality and Lemma~\ref{fgpro:detours} give
\[
\begin{aligned}
 P(E'\cap H\cap\{W>\alpha\})
 &\le \sqrt{2C/\alpha}\bigl(\E[\1_{E'}T_*]+1+M\bigr)
        +2\Delta/\alpha\\
 &\le C(1+M)\alpha^{-1/2}+2\Delta.
\end{aligned}
\]
Finally \(H^c\) requires an open edge of length greater than
\(\rho/16\). By \eqref{eq:R} its probability is bounded by
\[
 P(H^c)\le
 \sum_{\substack{xy\in E(D)\\ |x-y|>\rho/16}} w_{xy}
 \le C|D|^2e^{-c\rho}.
\]
Combining these bounds with \eqref{fgpro:delete} and using
\(1+M\le 2e^M\) proves \eqref{eq:glue}. The constants are independent
of the partition, the seed and all geometric parameters.
\end{proof}
\section{Short exits near a prescribed boundary set}\label{se:exit}

A sum over all possible long last edges can grow with the length of the boundary.
We compare their weight with that of chains that reach the boundary and take
one outward unit step. If no unit exit through \(I^+\) is reachable from
\(S\), we can open a chain and close the other edges at its inner vertices
so that its last edge becomes the unique such exit. Given the number of
steps, we can then recover the chain. This lets us sum over all boundary
locations at a cost independent of the size of the rectangle.

\begin{proof}[Proof of Proposition~\ref{pr:exit}]
Fix \(D,\cR,S,I,\rho\) as in the proposition, \(M\ge1\) and a partition
\(\xi\) of \(D\). All expectations are for the finite law \(P\) at the given
\(\beta,q\), with masses proportional to \(q^{k_\xi(\omega)}
\prod_{e\in\omega}w_e\), normalized over \(\omega\subseteq E(D)\).
The identifications enter only in the component count \(k_\xi\).
We use the original vertices and edges for paths and degrees.
Assume \(\rho\ge1\). For \(0\le\rho<1\) the bound follows at once
from \(1\le e^c|D|^2e^{-c\rho}\).

Put \(V=\cR\cap\Z^2\) and let \(X=X(\omega)\) consist of all vertices
reachable from \(S\) by open paths in \(V\), including \(S\) itself.
An open edge from \(X\) to \(D\setminus V\) extends such a path without
repeating a vertex. We may assume \(S\) and \(I\) are nonempty, since
otherwise there is no exit to consider. Write
\[
 I^+=\{p\in\partial\cR:\operatorname{dist}(p,I)\le2\},
 \qquad \cN=\cX_1(S,\cR,I^+)^c .
\]
For \(X\subseteq V\) let \(\cL_M(X)\) consist of pairs \((x,y)\) with
\(x\in X\), \(y\in D\setminus V\), \(|x-y|>M\) for which \(xy\) leaves
\(\cR\) at a point of \(I\). Set
\[
 L_M(X)=\sum_{(x,y)\in\cL_M(X)}w(x-y).
\]
On the event in the proposition, \(\cN\) holds since \(M\ge1\).
Moreover, some edge in \(\cL_M(X)\) is open, since an exit through \(I\)
of length at most \(M\) would also be an exit through \(I^+\).
For each candidate edge \(e=xy\), changing its state affects neither \(X\) nor
\(\cN\), since it goes outside \(V\) and has length greater than one.
Given all other edges its open probability is at most \(p_e\le w_e\)
by \eqref{eq:R}. Summing over the candidates gives
\begin{equation}\label{fxpro:reduction}
 P\bigl(\cX_\infty(S,\cR,I)\setminus\cX_M(S,\cR,I^+)\bigr)
 \le \E_P[\1_{\cN}L_M(X)] .
\end{equation}

For every lattice vertex \(v\in I^+\), mark the edge from \(v\) to
\(v+\nu\) for each outward coordinate unit normal \(\nu\) of a side
containing \(v\). These edges lie in \(E(D)\) since \(\rho\ge1\).
Let \(\Gamma(X)\) consist of the chains starting in \(X\), with all
inner vertices in \(V\setminus X\), that end with a marked edge directed
outwards. A marked edge from \(X\) alone qualifies. The final step is
axial even though \(\cN\) also excludes reachable diagonal unit exits
through \(I^+\). Earlier steps have no length restriction.
The chains need not be open. Define
\[
 Y(X)=\sum_{\gamma\in\Gamma(X)}\Lambda_{\lambda_0}(\gamma).
\]
We first compare \(L_M(X)\) with \(Y(X)\) for a fixed set \(X\), then
bound the expected weight \(Y(X)\) on \(\cN\).

\medskip
\noindent\emph{Replacing a long edge by chains.}
Choose \(a,b>0\) with \(a|z|\le\|z\|\le b|z|\) for \(z\in\R^2\).
By (E) and \(w\le\beta e^{\beta\sup J}J\), fix \(K<\infty\) with
\(w(z)\le K e^{-\|z\|}\). Decrease \(\eta\) in (E) if necessary so
\(0<\eta\le1/4\), and put \(\delta=1-2\eta\).
Let \(H(x,v)\) be the sum of \(\Lambda_{\lambda_0}\) over narrow chains
from \(x\) to \(v\), using just the empty chain of weight one for \(x=v\).
Then for some \(0<h\le1\),
\[
 H(x,v)\ge h e^{-\delta\|x-v\|}.
\]
In particular \(d=\min_{\nu\in\{\pm e_1,\pm e_2\}}w(\nu)>0\),
since the coordinate box between axial neighbors contains only its two
endpoints.

For \((x,y)\in\cL_M(X)\) take the last point \(p\) of \([x,y]\)
in \(\cR\). Choose a side containing \(p\), with outward normal \(\nu\),
and round \(p\) to a nearest lattice vertex \(v\) on that side.
Fix all ties deterministically. This includes \(p=x\) and the case
where the segment follows a side up to a corner. Since \(|p-v|\le1/2\),
we have \(v\in I^+\), and \(v(v+\nu)\) is marked.
Also \(\|x-v\|\le\|x-y\|+b/2\) since \(p\in[x,y]\).

For fixed \(x,v,\nu\), let \(A_{x,v,\nu}\) consist of the \(y\) with
\((x,y)\in\cL_M(X)\) for which this rule selects \(v,\nu\).
Of the two factors \(e^{-\eta\|x-y\|}\) left after extracting
\(e^{-\delta\|x-y\|}\), one gives the decay in \(M\) and the other
makes the sum over exterior endpoints uniformly bounded.
Writing \(U=\sum_{z\in\Z^2} e^{-\eta\|z\|}<\infty\), we get
\[
 \begin{aligned}
 \sum_{y\in A_{x,v,\nu}}w(x-y)
 &\le K e^{\delta b/2} e^{-\delta\|x-v\|} e^{-\eta a M} U\\
 &\le \frac{K e^{\delta b/2}U}{h\lambda_0 d}
       e^{-\eta a M} H(x,v)\lambda_0 w(\nu).
 \end{aligned}
\]
Every chain contributing to \(H(x,v)\) lies in \(V\) by the coordinate
box condition. Append the marked edge and retain the part beginning at
the last visit to \(X\). This gives a chain in \(\Gamma(X)\), even when
\(v\in X\). For each retained chain its last edge determines \(v,\nu\),
and its first vertex determines the endpoint of the discarded prefix.
Each prefix determines at most one original chain with that retained part,
including its starting point \(x\). The sum over \(y\) has already been taken.
Summing the prefix weights over all walks ending at the specified vertex,
including the empty walk, gives the upper bound
\[
 T=\sum_{j\ge0}(\lambda_0\varsigma)^j
   =\frac{1}{1-\lambda_0\varsigma},
\]
by summing backwards one step at a time. Here
\(\lambda_0\varsigma=\varsigma/(8q e^{\varsigma})<1\).
Since the weights multiply under concatenation, summing over \(x,v,\nu\)
yields
\begin{equation}\label{fxpro:comparison}
 L_M(X)\le \frac{K e^{\delta b/2}U T}{h\lambda_0 d}\,
               e^{-\eta a M}Y(X).
\end{equation}

\medskip
\noindent\emph{Recovering the chain from the new configuration.}
Take \(\omega\in\cN\) and a positive-weight chain
\(\gamma=(z_0,\dots,z_{m+1})\in\Gamma(X(\omega))\).
Let \(F\) consist of all edges of \(E(D)\) incident to at least one of
\(z_1,\dots,z_m\). Close all edges in \(F\), obtaining \(\omega_*\),
then open the \(m+1\) edges of \(\gamma\), obtaining \(\sigma\).
Before the opening step all chain edges are closed. For \(m\ge1\)
they belong to \(F\), and for \(m=0\) the only edge was closed by \(\cN\).

Every open path in \(V\) from \(S\) in the original configuration lies
entirely in \(X\), so the deletions preserve all these paths.
There were no open edges from \(X\) to \(V\setminus X\).
Each new inner vertex now has degree two in \(D\), with just the two
chain edges open. Consequently
\[
 X(\sigma)=X(\omega)\cup\{z_1,\dots,z_m\}.
\]
The last chain edge is the unique open edge from \(X(\sigma)\) leaving
\(\cR\) through \(I^+\) with length at most one. Indeed, any other
such edge from the old set was closed by \(\cN\), and none can leave
a new inner vertex off the chain.

Thus \(\sigma\) and \(m\) determine \(\gamma\). Orient the unique exit
outwards and trace back exactly \(m\) further edges, using the other
open edge at each inner vertex. No degree test at \(z_0\) is needed.
Removing the chain edges from \(\sigma\) now recovers \(\omega_*\).
For fixed \(\sigma,m\), all possible original configurations arise by
restoring subsets of \(F\) to \(\omega_*\), including any chain edges
that were originally open. For \(m=0\) only \(\omega_*\) is possible.
By the upper bound in \eqref{eq:R}, the total probability of these
configurations is at most
\[
 P(\omega_*)\prod_{e\in F}(1+w_e)
 \le P(\omega_*)\exp\Bigl(\sum_{e\in F}w_e\Bigr)
 \le P(\omega_*) e^{m\varsigma}.
\]
The last inequality sums the incident weights at each inner vertex.
The lower bound in \eqref{eq:R} applied to the \(m+1\) openings gives
\[
 \Lambda_{\lambda_0}(\gamma) P(\omega_*) e^{m\varsigma}
 \le P(\sigma)(\lambda_0 q)^{m+1} e^{m\varsigma}.
\]
Summing first over \(\sigma\) for fixed \(m\), then over \(m\), gives
\[
 \E_P[\1_{\cN}Y(X)]\le
 \sum_{m\ge0}(\lambda_0 q)^{m+1} e^{m\varsigma}
 =\frac{\lambda_0 q}{1-\lambda_0 q e^{\varsigma}},
 \qquad \lambda_0 q e^{\varsigma}=\frac18 .
\]
Combining this with \eqref{fxpro:reduction} and \eqref{fxpro:comparison}
bounds the probability in the proposition by
\[
 \frac{K e^{\delta b/2} U T q}{h d(1-\lambda_0 q e^{\varsigma})}\,
 e^{-\eta a M}.
\]
The bound is uniform in the partition and all the geometric data.
For \(\rho\ge1\) we have all the exterior axial neighbors used in
this argument, so the term involving \(\rho\) may then be omitted.

\end{proof}
\section{Free uniqueness and two seed displacements}\label{se:two}

Fix \(\beta\) satisfying (E), with \(1\le q<2\) and \(\theta^1>0\).
We adapt the argument for finite range in \cite{Finite}.
We first bound the expected number of small squares meeting two different
large clusters. This both gives uniqueness in the free limit and lets us
connect seeds over distances of order the cube root of the box size.
The latter estimate gives exits from the sides of tall rectangles.
By aligning exits at two scales we obtain a connection with a large
horizontal displacement, but with little control on its vertical component.
We will use parallel translates of this connection to obtain precise
vertical displacements and then recover the desired horizontal one.

Write \(P_D=\fr_D\) for the free law on \(E(D)\).
For a vertex set \(T\subset D\), \(P_D^T\) denotes the law with \(T\)
identified. We always test paths on the original vertices.
In particular, identifying \(T\) in a graph does not change whether a
set reaches \(T\), as one can stop at the first visit.
We use the conditional bounds in \eqref{eq:R}, positive association
and comparison under wiring and domain enlargement.

Write \(T(F,L)\) for the event that some open edge of length greater
than \(L\) has an endpoint in a finite set \(F\).
There are \(8j\) displacement vectors of length \(j\ge1\).
By (E), equivalence of norms and \(p_e\le\beta J_e\), for every
finite FK law \(P\) with any vertex identifications and all \(L\ge0\),
\begin{equation}\label{ftpro:tail}
 P(T(F,L))\le |F|\beta\sum_{|v|>L} J(v)\le C|F|e^{-cL}.
\end{equation}
Here \(J_e=J(y-x)\) for \(e=xy\). The same bound holds in the limits,
by first testing finitely many edges. Both axial unit interactions are
positive, since the coordinate box for such an edge admits no inner
vertex in a narrow chain. Hence the interaction graph is connected
and the couplings are summable. Put
\[
 \gamma=\left(\frac{2-q}{500}\right)^2,\qquad
 p(u)=\fr(S_u\nconn\infty).
\]
By \cite[Theorem~1]{FW}, \(\theta^0\ge\gamma\theta^1>0\).
Translation mixing of the free limit \cite[proof of Lemma~10]{FW} makes the invariant event
of percolation have probability one, so \(p(u)\downarrow0\).
Moreover \(p(u)>0\) for every finite \(u\). Indeed closing all edges
incident to \(S_u\) has probability at least
\(\exp(-\beta |S_u|\sum_v J(v))\), by successive conditional bounds
for finite collections of edges and then continuity from above.

\subsection{A finite two-cluster estimate}

For an integer \(\ell\ge1\) call a cluster large if it has at least
\(\ell\) vertices. Let \(\cD(A,B)\) mean that two distinct large clusters
meet \(A\) and \(B\), respectively, and let \(\cV(A)\) mean that no large
cluster meets \(A\). We suppress \(\ell\) from this notation.
In the following estimate a short path inside each square gives a
uniform chance of merging the two clusters. The difficulty is to sum
the effects of these local tests in a dependent measure.

The following estimate adapts the average over translates in
\cite[Lemma~9]{Finite}. The cluster-counting argument goes back to
Aizenman, Kesten and Newman \cite{AKN} and Hutchcroft
\cite[Theorem~1.6 and Corollary~1.7]{Hutchcroft}.
Wu and Yang used it for a box in Bernoulli percolation
\cite[Lemma~2.2]{WY1} and for a pair of vertices in the free
random-cluster measure \cite[Lemma~3.1]{WY}.

\begin{lemma}\label{ftpro:collision}
For each integer \(u\ge1\) there is \(C_u<\infty\) such that for all
integers \(N>u\) and \(\ell\ge1\),
\[
 \sum_{|z|\le N-u-1}
 P_{S_N}\bigl(\cD(S_{u+1}(z),S_{u+1}(z))\bigr)
 \le C_u |S_N|\ell^{-1/2}.
\]
\end{lemma}

\begin{proof}
Work under \(P=P_{S_N}\), with expectation \(\E\).
Fix distinct \(x,x'\in S_{u+1}\) and one residue class of centers
modulo \(2u+3\) in both coordinates. Its squares \(O_i=S_{u+1}(z_i)\)
in the sum are vertex-disjoint. Let \(F_i\) be the event of an open
connection between \(z_i+x\) and \(z_i+x'\) inside \(O_i\).
Write \(\Sigma_i\) for the sigma-field of all edges outside \(E(O_i)\) and put
\[
 r_i=P(F_i\mid\Sigma_i),\qquad \xi_i=r_i-\mathbf{1}_{F_i}.
\]
There is a uniform \(r_u>0\) with \(r_i\ge r_u\), by prescribing a path
of at most \(4(u+1)\) axial unit edges in \(O_i\) and using the minimum
of their two conditional lower bounds \(\pi_e\).

Let \(D_i=\cD(\{z_i+x\},\{z_i+x'\})\), and sum over clusters \(K\)
of the entire box to form
\[
 Y_i=\sum_{K:\, K\cap O_i\ne\varnothing}\min\{|K|/\ell,1\}.
\]
With \(\Sigma_i\) fixed, opening an edge in the square can only merge
clusters already meeting it. By subadditivity \(Y_i\) cannot increase.
If \(D_i\) is destroyed, the two large clusters of the pair merge and
\(Y_i\) drops by one. Thus \(Y_i-\mathbf{1}_{D_i}\) and \(\xi_i\)
are both decreasing in the unexposed edges. These edges have the
conditional FK law with the induced identifications. Conditional positive
association and \(\E(\xi_i\mid\Sigma_i)=0\) give
\[
 \E(\xi_iY_i)\ge \E(\xi_i\mathbf{1}_{D_i})
 =\E(r_i\mathbf{1}_{D_i})\ge r_u P(D_i),
\]
where \(D_i\) excludes \(F_i\).

Write \(C_y\) for the cluster of \(y\) and
\(\Xi_y=\sum_{i:\,O_i\cap C_y\ne\varnothing}\xi_i\).
Dividing each cluster's contribution equally among its vertices gives
\begin{equation}\label{ftpro:sum}
 r_u\sum_i P(D_i)\le
 \sum_{y\in S_N}\E\left[\frac{\Xi_y}{\max\{\ell,|C_y|\}}\right].
\end{equation}
Order the squares meeting \(C_y\) by their open graph distance from
\(y\), measured in numbers of edges, breaking ties by index.
Let \(\Xi_y^{(j)}\) sum the first \(j\) terms, or all of them if fewer.
We claim that
\[
 \E\bigl[(\Xi_y^{(j)})^2\bigr]\le j.
\]
Indeed, for \(h\ne i\), the event that \(h\) precedes \(i\) and
\(i\) occurs among the first \(j\) is \(\Sigma_i\)-measurable.
A path using an internal edge of \(O_i\) has already reached \(O_i\)
before taking that edge. Removing all such edges therefore preserves
the distance to \(O_i\), including infinite distance, and all arrivals
up to and including that distance when it is finite.
This also treats \(y\in O_i\) and edges jumping between squares.

Conditionally on \(\Sigma_i\), the indicator of \(F_h\) is fixed.
Opening edges in \(O_i\) can only coarsen the exterior partition
induced on \(O_h\), so \(r_h\), hence \(\xi_h\), is increasing in those edges.
Since \(\xi_i\) is decreasing and centered conditionally,
\(\E(\xi_h\xi_i\mid\Sigma_i)\le0\).
Multiplying by the measurable ordering event and averaging shows
that the ordered cross terms in the square have nonpositive expectation.
The diagonal sum is at most \(j\) pointwise, proving the claim.

At most \(|C_y|\) disjoint squares meet \(C_y\).
Using \(1/m=\sum_{j\ge m}1/(j(j+1))\) and Cauchy--Schwarz gives
\[
 \E\left[\frac{|\Xi_y|}{\max\{\ell,|C_y|\}}\right]
 =\sum_{j\ge\ell}
 \frac{\E[\mathbf{1}_{\{|C_y|\le j\}}|\Xi_y^{(j)}|]}{j(j+1)}
 \le\sum_{j\ge\ell} j^{-3/2}\le\frac{3}{\sqrt{\ell}} .
\]
Insert this bound into \eqref{ftpro:sum}, then sum over the
\((2u+3)^2\) residue classes and at most \(|S_{u+1}|^2\) ordered pairs.
Any two distinct large clusters meeting a square supply such a pair.
\end{proof}

\subsection{Uniqueness and joining inside a fixed square}

\begin{lemma}\label{le:uniq}
The free limit almost surely has exactly one infinite cluster.
For every integer \(u\ge1\) there are integers \(m=m(u)\) and
\(m'=m'(u)\), with \(m\) even and \(2(u+1)<m\le m'\), such that for
every \(a\in\Z^2\) and every finite \(D\supset S_{m'}(a)\),
\[
 P_D\bigl(\cU_D(a;u+1,m)\bigr)\ge1-1/u.
\]
\end{lemma}

\begin{proof}
Couple the free measures on \(S_N\) increasingly with union of law
\(\fr\), as in \cite{FW}. Two vertices belonging to different infinite
clusters remain disconnected in the smaller configuration. Fix \(u,\ell\)
and consider centers \(|z|\le\lfloor N/2\rfloor\).
For \(R=\lfloor N/2\rfloor-u-1\ge0\) and \(x\in S_{u+1}(z)\) we have
\(S_R(x)\subset S_N\). Thus the probability that some such \(x\)
belongs to a large cluster in the limit but loses that property in
\(S_N\) is at most
\[
 |S_{u+1}|\bigl[\fr(|C_0|\ge\ell)-P_{S_R}(|C_0|\ge\ell)\bigr].
\]
This uses the difference of marginals in the ordered coupling and
free domain comparison. It tends to zero as \(N\to\infty\), since
\(\ell\) connected vertices have a finite witness.

The probability that two distinct infinite clusters meet \(S_{u+1}(z)\)
is independent of \(z\). It is bounded by the probability in
Lemma~\ref{ftpro:collision} at \(z\) plus the last error.
Average over the indicated centers and take \(N\to\infty\).
The ratio \(|S_N|/|S_{\lfloor N/2\rfloor}|\) stays bounded, giving an
upper bound \(C'_u/\sqrt{\ell}\). Send \(\ell\to\infty\) and then
\(u\to\infty\). Almost surely there is at most one infinite cluster,
and we have already proved existence.

For fixed \(u\), all finite clusters meeting \(S_{u+1}\) are eventually
contained in \(S_{m/2}\) as even \(m\) increases. All vertices of
\(S_{u+1}\) in the infinite cluster are eventually joined inside
\(S_m\), by finitely many paths. Thus the first clause of
\(\cU_D(0;u+1,m)\), tested on \(E(S_m)\), holds with limiting
probability tending to one under \(\fr\).
Choose an even \(m>2(u+1)\) making its failure probability at most
\(1/(3u)\). Take \(m\) large enough also that the probability of a jump
from \(S_{m/2}\) to outside \(S_m\) is at most \(1/(3u)\) in any
containing volume, by \eqref{ftpro:tail} with bound \(Cm^2e^{-cm}\).

The first clause is a cylinder event. Its indicator is a finite linear
combination of indicators requiring specified edges to be open,
by expanding the closed-edge factors. For these increasing indicators
the expectations under \(P_D\) lie between those under \(P_{S_{m'}}\)
and \(\fr\) whenever \(D\supset S_{m'}\). Consequently we can choose
\(m'\ge m\) making the error for the first clause at most \(1/(3u)\)
uniformly in \(D\). Adding the three errors and translating proves the claim.
\end{proof}

Fix these radii throughout. We abbreviate \(\cJ_{D,u}(z,z')\) by
\(\cJ_D(z,z')\) and \(\cU_D(a;u+1,m(u))\) by \(\cU_D(a)\) in this section.
A connected witness of diameter greater than \(4m(u)\) meeting
\(S_u(a)\) reaches outside \(S_{m(u)}(a)\). On \(\cU_D(a)\) its path
out must first visit the annulus in the definition of \(\cU_D\).
Hence any two such witnesses join by open edges inside \(S_{m(u)}(a)\).
In particular, if both witnesses and that square lie in a subdomain,
we can join them there even when uniqueness was tested in \(D\).
We use domain comparison for \(\cJ\) and test \(\cU\) directly in the
ambient law.

\subsection{From percolation to exits on a specified side}

We shall use two finite-graph inequalities of Wu and Yang
\cite[Theorem~1.2 and Lemma~2.1]{WY}. For the first we take unit
vertex weights and threshold \(\ell\). In the notation above, for
\(P=P_H\) and subsets of a finite \(H\),
\begin{align}
 P(\cD(A,B)\cap\cV(S))
 &\le P(\cD(A,B))P(\cV(S))^\gamma,\label{ftpro:separation}\\
 P(S\nconn T)&\le P_H^T(S\nconn T)^\gamma.\label{ftpro:wiring}
\end{align}
The inequalities for \(1<q<2\) extend to \(q=1\) by continuity of
finite probabilities and of the positive exponent \(\gamma\).

\paragraph{A collar around the target.}
A path leaving a finite set can skip its entire geometric boundary.
We therefore compare escape in a large volume with escape into a collar,
charging any edge that jumps across it.
Take finite \(S\subset\Lambda\subset H\subset F\), put \(T=H\setminus\Lambda\)
and set
\[
 d_F=P_F(S\nconn (F\setminus\Lambda)),\qquad
 r_F=\beta\sum_{x\in\Lambda}\sum_{y\in F\setminus H}J(y-x).
\]
We have
\begin{equation}\label{ftpro:collar}
 P_H(S\nconn T)\le(d_F+r_F)^\gamma .
\end{equation}
Indeed, expose all edges of \(F\) outside \(E(H)\).
The probability of any open edge from \(\Lambda\) to \(F\setminus H\)
is at most \(r_F\). In every other exposure the induced partition on
\(H\) identifies vertices only within \(T\).
The first exit from \(\Lambda\) on a path from \(S\) must then reach
\(T\) by edges inside \(H\). Comparison with full wiring of \(T\)
on each such exposure yields
\[
 1-d_F\le r_F+P_H^T(S\conn T).
\]
The bound on the wired failure and \eqref{ftpro:wiring}
give \eqref{ftpro:collar}.

For fixed \(\Lambda,H\), exhaust the lattice by \(F\) in the increasing
free coupling. Escape has a finite witness, so
\(d_F\to\fr(S\nconn\Lambda^c)\le p(u)\) if \(S\) is a translate of
\(S_u\). If \(H\) contains every vertex within distance \(L\) of
\(\Lambda\), the full sum bounding \(r_F\) is at most
\(C|\Lambda|e^{-cL}\). We shall also use \eqref{ftpro:collar} with
finite \(F\), where we need only control jumps to \(F\setminus H\).

\begin{lemma}\label{ftpro:polynomial}
Put \(\varepsilon=\varepsilon(u)=2(2p(u))^\gamma\).
For sufficiently large \(u\) and every \(N\) large enough depending
on \(u\),
\[
 P_{S_{2N}}\bigl(\cJ_{S_{2N}}(0,v)\bigr)\ge1-3\varepsilon
 \qquad (v\in\Z^2,\ |v|\le N^{1/3}).
\]
\end{lemma}

\begin{proof}
In \(H=S_N\) take \(L=\lceil A\log N\rceil\),
\(\Lambda=S_{N-L}\) and \(\ell=\lfloor N/(4L)\rfloor\).
Choose \(A\) large enough that both the full collar error and
the probability of any open edge in \(H\) longer than \(L\)
are at most \(N^{-10}\) for large \(N\), using \eqref{ftpro:tail}.
For \(|z|\le 2N/3\), an exit from \(\Lambda\) starting in \(S_u(z)\)
covers distance at least \(N/3-L-u>N/4\). If each edge has length
at most \(L\), the path thus has at least \(\ell\) vertices. With
\(P=P_H\), \eqref{ftpro:collar} and its limiting form give
\begin{equation}\label{ftpro:void}
 P(\cV(S_u(z)))\le(p(u)+N^{-10})^\gamma+N^{-10}\le\varepsilon .
\end{equation}
The last estimate holds eventually since \(p(u)>0\) for fixed \(u\).

For \(v\ne0\), choose an axial nearest-neighbor path
\(a_0=0,\ldots,a_k=v\) of length \(k\le2N^{1/3}\)
in \(S_{\lfloor N^{1/3}\rfloor}\). For \(|z|\le N/2\) put
\(A_i=S_u(z+a_i)\). All these centers satisfy \eqref{ftpro:void}
for large \(N\). For \(s<i<t\), on \(\cD(A_s,A_t)\), a large cluster
meeting \(A_i\) is distinct from at least one of the two witnessing
clusters. Hence either \(\cV(A_i)\) occurs or we have
\(\cD(A_s,A_i)\) or \(\cD(A_i,A_t)\). By \eqref{ftpro:separation},
\[
 (1-\varepsilon^\gamma)P(\cD(A_s,A_t))
 \le P(\cD(A_s,A_i))+P(\cD(A_i,A_t)).
\]
Bisect each remaining interval of indices at an integer midpoint.
There are at most \(\lceil\log_2 k\rceil\) levels, and each consecutive
pair is counted once. Choose \(u\) large enough that
\((1-\varepsilon^\gamma)^{-1}\le2^{1/10}\).
Since \(2^{\lceil\log_2 k\rceil/10}\le2k^{1/10}\), we get
\[
 P(\cD(A_0,A_k))
 \le 2k^{1/10}\sum_{i=0}^{k-1}P(\cD(A_i,A_{i+1})).
\]
Both sets in the \(i\)-th summand lie in \(S_{u+1}(z+a_i)\).
Averaging over \(z\), Lemma~\ref{ftpro:collision} bounds each summand's
mean by \(C_u/\sqrt{\ell}\), since \(z\mapsto z+a_i\) is injective,
the squares lie in \(S_N\), and the ratio of the two box sizes is bounded.
The mean on the left is at most
\[
 C_u k^{11/10}\ell^{-1/2}
 \le C'_u N^{11/30-1/2}\sqrt{\log N}\longrightarrow0 .
\]
The estimate is uniform in \(v\). Choose a center, possibly depending
on \(v\), at which \(P(\cD(A_0,A_k))\le\varepsilon\).
Outside this event and the two endpoint void events, a common large
cluster meets both seeds. Eventually \(\ell>|S_{4m(u)}|\), so this
cluster has diameter greater than \(4m(u)\). For \(v=0\) a single
application of \eqref{ftpro:void} at the origin suffices.
Translation by \(-z\) in the nonzero case and free comparison with
\(S_{2N}\supset S_N-z\) prove the assertion.
\end{proof}

Put \(h(n)=54n^3\) and
\[
 \Omega_n=[-n,n]\times[-h(n),h(n)],\qquad
 H_n=[-2n,2n]\times[-h(n),h(n)].
\]
We intersect rectangles with \(\Z^2\) when using them as vertex sets.
For an interval \(I\subset\R\), let \(E_n(I)\) be the event in \(H_n\)
of an open path from \(S_u\) whose vertices except the last are in
\(\Omega_n\), whose last vertex has first coordinate greater than \(n\),
and whose last edge leaves \(\Omega_n\) at height in \(I\).
We use the height of the actual intersection with the right side,
including its endpoints. For every sufficiently large \(u\), and all
\(n\) large enough depending on \(u\),
\begin{equation}\label{ftpro:side}
 P_{H_n}(E_n(\R)^c)\le\varepsilon_1,\qquad
 \varepsilon_1=(4\varepsilon)^{\gamma/2}.
\end{equation}
To see this, use \eqref{ftpro:collar} with
\(S=S_u\), \(\Lambda=\Omega_n\), \(H=H_n\), \(F=S_{h(n)}\).
Lemma~\ref{ftpro:polynomial} at \(N=27n^3\), \(v=(2n,0)\)
gives \(d_F\le3\varepsilon\), since \(2N=h(n)\),
\(2n\le N^{1/3}\) and \(S_u(v)\) is outside \(\Omega_n\).
The sets \(F\) and \(\Omega_n\) have equal height, so every point of
\(F\setminus H_n\) is horizontally more than \(n\) from \(\Omega_n\).
Thus \(r_F\le C|\Omega_n|e^{-cn}\le\varepsilon\) eventually.
In \(H_n\) the first exit is either a left or a right exit, even for
a path leaving at a corner. By central inversion the failure events
for the two sides have equal probabilities. Positive association for
these decreasing events bounds the square of their common probability
by the probability of no exit, at most \((4\varepsilon)^\gamma\).
This proves \eqref{ftpro:side} without assuming either coordinate reflection.

\subsection{Separating three intervals of exit heights}

Take \(n=2^k\), \(k\ge k_0(u)\) large enough for \eqref{ftpro:side},
and \(\mu=\varepsilon_1^{1/4}\). For sufficiently large \(u\)
there exist heights \(-h(n)\le s_k<t_k\le h(n)\) such that
\[
 E_n((-\infty,s_k]),\qquad E_n([s_k,t_k]),\qquad E_n([t_k,\infty))
\]
each have probability at least \(1-\mu\) in \(H_n\), and
\begin{equation}\label{ftpro:width}
 8<W_k:=t_k-s_k\le108\cdot8^k .
\end{equation}
Indeed there are finitely many possible exit heights.
Choose the largest such \(t\) for which \(E_n([t,\infty))\) has
probability at least \(1-\mu^2\). Such a choice exists by
\eqref{ftpro:side}. The strict upper event \(E_n((t,\infty))\)
then fails with probability greater than \(\mu^2\), including when
\(t\) is the last possible height. Its failure together with failure
of \(E_n((-\infty,t])\) is exactly failure of all right exits.
By positive association these two failure probabilities have
product at most \(\varepsilon_1=\mu^4\). Thus the lower event through
\(t\) fails with probability at most \(\mu^2\).
Now choose the largest possible \(s\le t\) for which \(E_n([s,t])\)
has probability at least \(1-\mu\). Failure of \(E_n((s,t])\) has
probability greater than \(\mu\), so the same argument within
\((-\infty,t]\) gives failure probability at most \(\mu\) for
\(E_n((-\infty,s])\). Take \(s_k=s\) and \(t_k=t\).

An interval of length at most \(8\) cannot carry the middle event
with this probability for large \(u\). For a fixed displacement
\(d=(d_1,d_2)\) with \(d_1>0\), the initial abscissa \(x_1\) of a
right exit must satisfy \(n-d_1<x_1\le n\).
For each of these at most \(d_1\) integers, the exit height is
\(x_2+(n-x_1)d_2/d_1\), leaving at most nine integer choices of \(x_2\).
This includes departure from the side itself.
By successive closing bounds the probability of closing all possible
exit edges into this interval is at least
\[
 \exp\left(-9\beta\sum_{d:\,d_1>0}d_1J(d)\right)>0 .
\]
The bound is uniform in the interval and the scale, whereas \(\mu\to0\).
This proves the strict lower bound in \eqref{ftpro:width}, and the
upper bound is \(2h(n)\).

\subsection{Aligning exits at two scales}

Fix \(\Theta\ge2\). Call an index \(k\ge k_0\) good if there is an
index \(j\) with
\[
 k_0\le j\le k-2,\qquad W_k\le\Theta W_j .
\]
We first obtain one displacement at any good index. Its horizontal
component will be comparable to \(2^k\).

\begin{lemma}\label{ftpro:aligned}
For each fixed \(\Theta\ge2\) and \(\tau>0\), for all sufficiently
large \(u\) and then all sufficiently large starting indices \(k_0\),
the following holds at every good \(k\).
Put \(n=2^k\), \(h=h(n)\) and \(D(n)=[-3n,3n]\times[-3h,3h]\).
There exists \(v\in\Z^2\) with
\[
 3n/4\le |v_1|\le n,\qquad |v_2|\le2h,\qquad
 P_{D(n)}\bigl(\cJ_{D(n)}(0,v)\bigr)\ge1-\tau .
\]
\end{lemma}

\begin{proof}
Fix a witnessing \(j\), and put \(n'=2^j,\ h'=h(n')\).
Partition \([s_k,t_k]\) into \(l=\lceil4\Theta\rceil\) equal closed
intervals, with shared endpoints. Their exit failures are positively
associated, and simultaneous failure has probability at most \(\mu\).
Thus some interval \(I\) has
\[
 |I|\le W_j/4,\qquad
 P_{H_n}(E_n(I)^c)\le\mu_1:=\mu^{1/l}.
\]
Choose an integer \(b\) taking the midpoint of \(I\) to within \(1/2\)
of the midpoint of \([s_j,t_j]\) by translation.
The extra space needed for the enlargement in Proposition~\ref{pr:exit}
is available, since
\[
 I+b+[-2,2]\subset(s_j,t_j),\qquad
 3W_j/8-1/2-2>0
\]
by \eqref{ftpro:width}. Set \(v=(n'-n,b)\).
Then \(n'\le n/4\), \(h'\le h/64\), and
\(|b|\le h+h'+1\le2h\), as required.

Work in \(D=D(n)\) under \(P_D\). For Propositions~\ref{pr:glue}
and~\ref{pr:exit} take \(\rho=n/8\) and
\[
 \begin{aligned}
 A_0&=S_u,\qquad D_A=\Omega_{n'},\qquad B_1=S_u(v),\\
 \cR&=[n'-2n,n']\times[b-h-n,b+h+n],\\
 I_0&=\{n'\}\times(I+b),\qquad I_G=I_0^+ .
 \end{aligned}
\]
Here and below \(D_B=(\cR\cap\Z^2)\setminus A_0\).
For \(n'>u\) and \(n\) large, \(A_0\subset D_A\) and \(B_1\subset\cR\),
with
\(\operatorname{dist}(B_1,D_A)\ge n-2n'-u\ge n/2-u\ge\rho\).
Both \(H_{n'}\) and \(v+H_n\) lie in \(D\), the latter having
horizontal extent \([n'-3n,n'+n]\) and absolute heights at most
\(|b|+h\). The rectangle \(\cR\) lies between abscissae \(-2n\)
and \(n\), with absolute heights at most \(2h+h'+1+n\).
This leaves the full \(\rho\)-neighborhood of \(\cR\) and of
\(D_A\) in \(D\). The right side of \(\cR\) meets \(D_A\)
since \(|b|\le h+h'+1\). We use the bounded last edge in
Proposition~\ref{pr:glue}. The distance of \(I_0\) from both corners
on its side is at least \(n\), so \(I_G\) stays on that side,
strictly between heights \(s_j\) and \(t_j\).

\paragraph{Why the two arms force an intersection.}
With probability at least \(1-2\mu\), the two outer exit events at
scale \(n'\) hold in \(H_{n'}\), by domain comparison and a union bound.
We prove they imply \(\cA\) for \(I_G\).
On each open path keep the part beginning at its last vertex
\(x_0\in A_0\). All its remaining edges are in \(\cK\), including
the last one, since the earlier vertices belong to \(D_A\) and the
last is strictly to the right of \(n'\).
Adjoin the allowed segment from \(0\) to \(x_0\) and clip the last
edge at the right side. We obtain two curves from \(0\) in the strip
\(-n'\le x_1\le n'\), ending at heights at most \(s_j\) and at least
\(t_j\) on \(x_1=n'\), respectively.

Extend both endpoints horizontally to \(x_1=n'+1\) and join them
vertically there. Following the first curve out and the second back
now gives a closed polygonal walk.
For any \(B\)-path, open or not, clip its polygon at its actual exit
in \(I_G\) and extend it horizontally to \(x_1=n'+2\).
The starting abscissa is at most \(n'-n+u<-n'\).
Up to the clip the polygon is in \(\cR\) by convexity.
If it avoided the two retained curves, it could not hit either added
horizontal segment, since even a hit at \(x_1=n'\) would be on a
retained curve. Its extension is strictly between their two heights,
and crosses the added vertical segment exactly once, transversely.

This is impossible. The winding number of the closed walk is zero
at both endpoints of the extended polygon, which lie outside its
horizontal extent. It is constant along any portion disjoint from
the walk and changes by \(\pm1\) at an isolated
transverse crossing of a single oriented segment. Indeed the signed
count of intersections with a generic ray from the moving point
changes there by just the contribution from that segment.
This argument allows self-intersections and retracings elsewhere.
The required hit therefore occurs on the original polygon, including
the possibility of an earlier visit to the side.
This proves \(\cA\) for every admissible \(B\)-path and gives
\(P_D(\cA^c)\le2\mu\).

\paragraph{Obtaining an open path.}
By comparison, the translated event \(E_n(I)\) in \(v+H_n\) has
failure probability at most \(\mu_1\). It implies
\(\cX_\infty(B_1,\cR,I_0)\) since \(v+\Omega_n\) has the same right
side abscissa as \(\cR\), and even the last vertex has height in
\([b-h,b+h]\).
By Proposition~\ref{pr:exit}, except for an additional probability
\(Ce^{-cM}+C|D|^2e^{-c\rho}\), we have
\(\cX_M(B_1,\cR,I_G)\). On disconnection of the seeds any such open
path avoids \(A_0\), including at its last vertex, and witnesses \(\cB\).
Conversely a connection has diameter at least \(|v|-2u>4m(u)\)
once \(n\) is sufficiently large. Thus \eqref{eq:glue} gives
\begin{equation}\label{ftpro:aligned-error}
 \begin{aligned}
 P_D(\cJ_D(0,v)^c)
 &\le \mu_1+2\mu(1+e^{C\alpha})\\
 &\quad +Ce^{-cM}+Ce^{CM}\alpha^{-1/2}
                 +Cn^8e^{-cn/8}.
 \end{aligned}
\end{equation}
Here \(|D|\le Cn^4\) accounts for both volume errors.
Choose \(M\) large and then \(\alpha\) large to make the two terms
depending only on them sum to less than \(\tau/3\).
With these fixed, take \(u\) large for the first line to be less than
\(\tau/3\), since \(l\) is fixed. Take \(k_0\) large enough for the
geometry and the last error. This works for all the stated pairs of scales.
\end{proof}

There are few indices \(k\ge k_0\) that are not good. Indeed, list
these bad indices as \(b_1<b_2<\cdots\). Since \(b_{i+2}-b_i\ge2\),
we have \(W_{b_{i+2}}>\Theta W_{b_i}\).
By \eqref{ftpro:width} the widths up to index \(K\) are greater than
\(8\) and at most \(108\cdot8^K<2^{7+3K}\).
Each of the even and odd sublists can thus have at most
\(1+(7+3K)/\log_2\Theta\) entries up to \(K\). In particular,
\begin{equation}\label{ftpro:bad}
 \#\{k_0\le k\le K:\ k\text{ bad}\}
 \le 2+\frac{2(7+3K)}{\log_2\Theta}.
\end{equation}

\subsection{Vertical connections at a sequence of scales}

We use two parallel sequences of translates of the displacement from
Lemma~\ref{ftpro:aligned}. A vertical connection at any one of several
well-separated positions will then suffice to connect the two sequences.

\begin{lemma}\label{ftpro:vertical}
Fix an even integer \(\nu\ge128\) and put \(a_\nu=2^{2-\nu/2}\).
For every sufficiently large fixed \(u\), there are infinitely many
dyadic \(n\) such that
\[
 P_{\Omega_n}\bigl(\cJ_{\Omega_n}(0,(0,y))\bigr)\ge1-a_\nu
 \qquad\text{for every integer }0\le y\le n^3 .
\]
The bound is for each height separately.
\end{lemma}

\begin{proof}
Take \(r=\lceil\log_2(8\nu)\rceil\), so \(8\nu\le2^r<16\nu\), and put
\(\Theta=2^{100r}\), \(L=2^{\nu/2}\).
Choose \(\tau>0\) with \(10\nu\tau\le2^{-\nu}\).
Take \(u\) large enough for Lemma~\ref{ftpro:aligned} and
\(11\nu/u\le2^{-\nu}\), and then take \(k_0\) sufficiently large.
For \(k\ge k_0\), \(n=2^k\), let \(d_k\) be the largest integer
at most \(8^k\) such that
\[
 P_{\Omega_n}\bigl(\cJ_{\Omega_n}(0,(0,y))\bigr)\ge1/2
 \qquad (y\in\Z,\ 0\le y\le d_k).
\]
We may assume \(d_k\ge1\) by Lemma~\ref{ftpro:polynomial} at
\(N=\lfloor n/2\rfloor\), since \(S_{2N}\subset\Omega_n\)
and we take \(3\varepsilon\le1/2\). Also \(d_k\) is nondecreasing
by free comparison, as \(u\) and \(m(u)\) are fixed.

For a good \(k\), let \(n_*=2^{k+r}\). We claim that for every integer
\(0\le y\le\min\{Ld_k,8^{k+r}\}\),
\begin{equation}\label{ftpro:amplify}
 P_{\Omega_{n_*}}\bigl(\cJ_{\Omega_{n_*}}(0,(0,y))^c\bigr)
 \le L(2^{-\nu}+10\nu\tau+11\nu/u).
\end{equation}
First take an integer \(0\le y\le d_k\). Let \(v\) be given by
Lemma~\ref{ftpro:aligned} and put \(h=h(n)\),
\[
 z_i=iv,\qquad z'_i=iv+(0,y),\qquad 0\le i\le5(\nu-1).
\]
Use the free law in
\[
 \Delta_y=[-8\nu n,8\nu n]\times[-(10\nu+4)h,(10\nu+4)h+y].
\]
Every translate of \(D(n)\) centered on either sequence fits in
\(\Delta_y\), since \(5(\nu-1)n+3n\le8\nu n\) and
\(10(\nu-1)h+3h\le(10\nu+4)h\). So do the corresponding translates
of \(\Omega_n\) and, for \(n\) large, each center's \(m'(u)\)-square.

Require \(\cJ_{\Delta_y}\) between successive centers on both sequences,
and \(\cU_{\Delta_y}\) at every center. There are \(10(\nu-1)\)
links and \(2(5(\nu-1)+1)\) centers counted with multiplicity.
By free comparison for the links and Lemma~\ref{le:uniq} for the
centers, the total failure probability is at most
\(10\nu\tau+10\nu/u\).

For \(0\le i<\nu\), test the vertical connection \(\cJ\) from
\(z_{5i}\) to \(z'_{5i}\) inside \(z_{5i}+\Omega_n\).
These \(\nu\) boxes are disjoint, as their horizontal spacing is
\(5|v_1|\ge15n/4>2n\). Delete all edges except the internal edges of
the test boxes. The resulting law there is a product of free laws,
each giving its test probability at least \(1/2\) by definition of
\(d_k\). Since some test succeeding is increasing, free comparison
bounds the probability that all tests fail in \(\Delta_y\) by
\(2^{-\nu}\). This bound is unconditional. Combining it with the
preceding failures by a union bound avoids conditioning on the
successive links. On joint success, uniqueness joins the two sequences
through a successful vertical witness. The resulting cluster retains
that entire witness, so it gives \(\cJ_{\Delta_y}(0,(0,y))\) even
when \(y=0\).

Now split an integer \(y\) in the range of \eqref{ftpro:amplify}
into at most \(L\) integer increments in \([0,d_k]\), using one zero
increment for \(y=0\). For each increment \(t\) translate \(\Delta_t\)
vertically by the preceding partial sum. These rectangles all fit
in \(\Omega_{n_*}\), since \(8\nu\le2^r\) and
\[
 (10\nu+4)h+8^{k+r}
 \le \left(\frac{10\nu+4}{(8\nu)^3}+\frac1{54}\right)h(n_*)
 \le h(n_*)/2 .
\]
Here \(h(n_*)=2^{3r}h\), and \(10\nu+4\le11\nu\).
The \(m'(u)\)-squares at the partial sums also fit for large \(n\).
Transfer just the increasing connection events to the larger volume,
and require \(\cU_{\Omega_{n_*}}\) at the internal partial sums,
at additional cost at most \(L/u\). The witnesses join there.
This gives a failure bound
\(L(2^{-\nu}+10\nu\tau+10\nu/u)+L/u\), proving
\eqref{ftpro:amplify}.

Its right hand side is at most \(3\cdot2^{-\nu/2}\le a_\nu\le1/2\).
Thus at every good \(k\),
\[
 d_{k+r}\ge\min\{2^{\nu/2}d_k,8^{k+r}\}.
\]
To see that \eqref{ftpro:amplify} reaches the full height infinitely
often, start at any \(K_0\ge k_0\).
Of the \(m\) indices \(K_0,K_0+r,\ldots,K_0+(m-1)r\), at most
\[
 2+\frac{2(7+3(K_0+mr))}{100r}
\]
are bad by \eqref{ftpro:bad}. The coefficient of \(m\) is \(6/100\),
so for all large \(m\) at least \(3m/4\) indices are good.
If \(2^{\nu/2}d_k<8^{k+r}\) at all these good indices, monotonicity
at the bad indices would give
\[
 2^{3\nu m/8}\le d_{K_0+mr}\le2^{3K_0+3mr}.
\]
This fails for large \(m\), since \(r<4+\log_2\nu\) and
\(8(4+\log_2\nu)<\nu\) for \(\nu\ge128\). The latter inequality
holds at \(128\) and the difference increases thereafter.
Thus for some good \(k\ge K_0\), \eqref{ftpro:amplify} covers all
heights up to \(8^{k+r}=n_*^3\). Since \(K_0\) was arbitrary, this
proves the lemma.
\end{proof}

\subsection{Both displacements in the same rectangle}

\begin{proof}[Proof of Proposition~\ref{pr:two}]
Write \(X=4n\), \(Y=n^3\) and
\[
 b=54\cdot8^3=27648,\qquad C_5=b+56=27704.
\]
Take \(n\) sufficiently large from Lemma~\ref{ftpro:vertical} for
parameters \(\nu,u\) to be fixed below, and put
\(D=[-4X,4X]\times[-C_5Y,C_5Y]\) on the lattice.
The vertical conclusion already holds with failure at most \(a_\nu\)
by comparison with \(\Omega_n\). For the horizontal conclusion we
place a string of vertical connections through the target seed, long
enough to intercept any right exit from \(\Omega_{8n}\).

Let \(z_i=(4n,iY)\), \(-b-1\le i\le b+1\). In the free law of \(D\)
use the following data for Propositions~\ref{pr:glue} and~\ref{pr:exit},
\[
 \begin{aligned}
 A_0&=S_u(z_{-b-1}),\qquad B_1=S_u,\qquad \rho=n/8,\\
 D_A&=[3n,5n]\times[-(b+55)Y,(b+55)Y],\\
 \cR&=[-8n,8n]\times[-bY-n,bY+n],\\
 I_0&=\{8n\}\times[-bY,bY],\qquad I_G=I_0^+ .
 \end{aligned}
\]
Indeed \(h(8n)=bY\) and \(H_{8n}\) fits in \(D\) with horizontal
half-width exactly \(16n\).
The vertical margins in \(D\) around \(D_A\) and \(\cR\) are \(Y\)
and \(56Y-n\), respectively, and the horizontal margins are at least
\(8n\). They contain the required collars.
The set \(B_1\) is in \(\cR\) at distance at least \(3n-u\) from
\(D_A\). The seed \(A_0\) lies in \(D_A\) strictly below \(\cR\)
since \(Y-u>n\). Both horizontal sides of \(\cR\) meet \(D_A\).
We again use the bounded last edge, with \(I_0\) at distance \(n\)
from both right corners.

The event \(E_{8n}(\R)\) in \(H_{8n}\) implies
\(\cX_\infty(B_1,\cR,I_0)\), since all its vertices, including the
last, have heights in \([-bY,bY]\) and the right side abscissa is
unchanged. By comparison, \eqref{ftpro:side} and Proposition~\ref{pr:exit},
\[
 P_D(\cX_M(B_1,\cR,I_G)^c)
 \le\varepsilon_1+Ce^{-cM}+Cn^8e^{-cn/8}.
\]
On seed disconnection any such open exit path witnesses \(\cB\).

Let \(Q\) require all \(2b+2\) events
\(\cJ_{z_i+\Omega_n}(z_i,z_{i+1})\), \(-b-1\le i\le b\), and all
\(2b+3\) events \(\cU_D(z_i)\), including at both ends.
The translates \(z_i+\Omega_n\) lie in \(D_A\), since their horizontal
half-width is \(n\) and their absolute heights are at most
\((b+1+54)Y\). The \(m'(u)\)-squares at the centers also fit for
large \(n\). By Lemmas~\ref{ftpro:vertical} and~\ref{le:uniq}
and comparison for the connection events,
\begin{equation}\label{ftpro:string}
 P_D(Q^c)\le e_2:=(2b+3)(a_\nu+1/u).
\end{equation}

On \(Q\), the witnesses join inside \(D_A\), as the joining paths
are contained in the \(m(u)\)-squares. Take a simple open path there
from the bottom seed to the top seed and keep it from its last visit
to \(A_0\). Its remaining edges belong to \(\cK\).
The retained curve in \(3n\le x_1\le5n\) starts strictly below
\(\cR\) and ends strictly above it. A \(B\)-polygon clipped at its
exit in \(I_G\) runs in \(\cR\) from strictly left of this strip to
strictly right of it. To see that the curves meet, take the portion
of the retained curve ending at its first hit of the top side and
starting at its last hit of the bottom side before then.
Extend this portion outwards by one vertical unit at each end,
then horizontally to \(x_1=8n+1\), and close the walk vertically there.
If the clipped polygon avoided the portion, its horizontal extension
to \(x_1=8n+2\) would cross the walk just once on the added vertical
segment. As in Lemma~\ref{ftpro:aligned}, both endpoints have winding
number zero, a contradiction. The argument includes contacts on the
boundary and uses no openness of the \(B\)-path. Hence \(Q\subset\cA\).

On \(Q\), a connection between \(B_1\) and \(A_0\) has diameter at
least \(4n-2u>4m(u)\) and joins the vertical string by uniqueness
at the bottom seed. In particular its cluster meets \(S_u(z_0)\).
Combining the exit estimate, \eqref{ftpro:string} and \eqref{eq:glue}
gives
\begin{equation}\label{ftpro:final}
 \begin{aligned}
 P_D(\cJ_D(0,(X,0))^c)
 &\le\varepsilon_1+(1+e^{C\alpha})e_2\\
 &\quad +Ce^{-cM}+Ce^{CM}\alpha^{-1/2}+Cn^8e^{-cn/8}.
 \end{aligned}
\end{equation}

Finally fix \(\delta>0\). Choose \(M\ge1\) and then \(\alpha\ge1\)
in \eqref{ftpro:final} to make
\(Ce^{-cM}+Ce^{CM}\alpha^{-1/2}<\delta/4\).
Choose an even \(\nu\ge128\) so that \(a_\nu<\delta\) and
\[
 (1+e^{C\alpha})(2b+3)a_\nu<\delta/4 .
\]
This fixes \(r,\Theta\) and a choice of \(\tau\) in
Lemma~\ref{ftpro:vertical}. Use separate choices of \(M,\alpha\)
in \eqref{ftpro:aligned-error} for this \(\tau\).
Now fix one integer \(u\ge1/\delta\) large enough for both lemmas,
including \(11\nu/u\le2^{-\nu}\), and so that
\[
 \varepsilon_1+(1+e^{C\alpha})(2b+3)/u<\delta/4
\]
with the final \(\alpha\). All size requirements, including those
on \(m'(u)\), can now be imposed by taking \(k_0\) large.
Discarding finitely many of the resulting \(n\) makes the last
volume error in \eqref{ftpro:final} less than \(\delta/4\).
The two separate probability bounds hold for every remaining \(n\)
with the same \(u\).
\end{proof}
\section{Rings and finite truncation}\label{se:ring}

Assume (E) at \(\beta>0\), \(1\le q<2\) and \(\theta^1(\beta)>0\).
We will construct a finite block in which connections to the next two
blocks can be joined with high probability under \emph{every} partition
of its vertices. This uniformity will let us change the interaction
outside the block. The two connections come from
Proposition~\ref{pr:two}. For the joins, Lemma~\ref{le:uniq} gives
local uniqueness under free boundary conditions, but the event
\(\cU\) need not be increasing. We first use the free estimate to build
an increasing event, the presence of a ring around a square. We then
use gluing to obtain local uniqueness for arbitrary partitions.

\subsection{A ring of translated rectangles}

Write
\[
 X=4n,\qquad Y=n^3,\qquad
 W=[-4X,4X]\times[-C_5Y,C_5Y],\qquad D=W\cap\Z^2,
\]
with \(C_5=27704\) as in Proposition~\ref{pr:two}. Set \(g=10C_5\).
Traverse the boundary of \([-g,g]^2\) counterclockwise in unit
steps starting at \((g,0)\), and apply \((i,j)\mapsto(iX,jY)\) to
the successive vertices. This gives
\(z_0=(gX,0),z_1,\ldots,z_{8g}=z_0\). Put
\[
 W_h=z_h+W,\qquad \Delta=\bigcup_{0\le h<8g}(z_h+D).
\]
For \(Y\ge X\) each \(W_h\) lies in
\begin{equation}\label{frpro:annulus}
 \{v\in\R^2:X<|v|\le 2gY\}.
\end{equation}
Indeed one coordinate has absolute value at least \((g-4)X\) or
\((g-C_5)Y\), also at a corner. The two upper bounds are
\((g+4)X\) and \((g+C_5)Y\).

Take \(b=S_u(z_0)\) with \(u\le X\). Use the paths defining
\(\cK\) for \(A_0=b\), \(D_A=\Delta\), with two further restrictions.
The last vertex must also lie in \(\Delta\), and the two ends of
each edge must belong to a common \(W_h\), which may vary from edge
to edge. Collect the segments of these open paths and the segments
\([x,z_0]\) for their initial vertices \(x\). Let \(\cO\) be the
event that these segments support a closed polygonal walk of nonzero
winding number about \(0\). The common rectangle condition keeps
the entire walk in \eqref{frpro:annulus}, by convexity. An edge with
both ends in \(\Delta\) alone could pass through the origin.
The event \(\cO\) is increasing and depends only on
\(E(\Delta)\setminus E(b)\).

\begin{lemma}\label{frpro:ring}
For every \(0<\varepsilon<1\) there are a fixed integer \(u\ge1\)
and infinitely many \(n\) for which \(\cO\) has probability at least
\(1-\varepsilon\) in every finite volume containing \(\Delta\), with
any partition of its vertices.
\end{lemma}

\begin{proof}
Use Proposition~\ref{pr:two} with
\(\delta_1=\varepsilon/(24g)\), giving \(u\ge1/\delta_1\) and
an unbounded sequence of \(n\). Write \(m=m(u)\), \(m'=m'(u)\).
Discard finitely many scales so that \(Y\ge X>4m+2u\) and each
\(W_h\) contains \(S_{m'}(z_h)\).

For a horizontal step take \(z\) to be the endpoint with smaller
first coordinate, and for a vertical step the one with smaller
second coordinate. Let \(z'\) be the other endpoint.
Then \(z'-z\) equals \((X,0)\) or \((0,Y)\). Both \(m\)-squares
are in \(z+D\), since the margins after taking the step are at
least \(3X\) horizontally and \((C_5-1)Y\) vertically.
Under \(\fr_\Delta\) require
\(\cJ_{z+D,u}(z,z')\) for each step. Each failure costs at most
\(\delta_1\) by translation and free domain comparison. A step
in the negative direction uses the connection backwards, so no
reflection symmetry is needed. Also require
\(\cU_\Delta(z_h;u+1,m)\) at each of the \(8g\) vertices. Each of
these failures costs at most \(1/u\) by Lemma~\ref{le:uniq}.
The union bound gives total failure probability at most
\(16g\delta_1\le\varepsilon\).

On success choose a path between the seed squares for each step in
its indicated rectangle. Viewed from a common endpoint \(z_h\),
both incident paths leave \(S_m(z_h)\), since their far seeds lie
outside it. The second clause of \(\cU_\Delta\) forces each path to
visit \(S_m(z_h)\setminus S_{m/2}(z_h)\) before its first exit.
The first clause therefore joins their endpoints at this seed by
an open path in \(S_m(z_h)\). Inserting all these links gives a
closed walk of open edges visiting \(b\).

Its winding number is one. Deform each step path to the straight
step and each link to its vertex \(z_h\) by linear interpolation,
parametrizing the pieces in traversal order. Adjacent deformations
agree at the shared endpoints. Each stays in a single convex
rectangle \(W_h\) avoiding the origin, so the winding number agrees
with that of the rescaled rectangle, even if the walk intersects
itself or retraces edges.

In cyclic order replace every maximal run of vertices in \(b\), from
\(x\) to \(y\), by the two segments \([x,z_0]\), \([z_0,y]\).
This includes singleton runs \(x=y\). It preserves winding by
convexity of the real square of radius \(u\) about \(z_0\). Both
endpoints of the run have an incident edge leaving \(b\), so their
segments are allowed by the corresponding one-edge paths.
To check a retained edge \(e\), use the graph of the original walk,
with adjacency only at actual vertices. Choose the end of \(e\)
nearer to \(b\) in graph distance, breaking ties arbitrarily.
A shortest path from \(b\) to this end has no further visit to \(b\)
and cannot have visited the other end, which would be strictly nearer.
Appending \(e\) gives a self-avoiding path of the required kind.
All its edges satisfy the common rectangle condition, including
edges of the links. Thus the modified walk witnesses \(\cO\).

This proves \(\fr_\Delta(\cO)\ge1-\varepsilon\). Comparison for
the increasing event \(\cO\) gives the assertion in every containing
volume and for every partition.
\end{proof}

\subsection{Local uniqueness for every partition}

A path from a small central square to a distant annulus must cross
the ring geometrically. Proposition~\ref{pr:glue} can then connect
its starting vertex to the seed \(b\). To join several such vertices
we also need the seed itself to be connected. This may be unlikely
at one scale. We test many seeds, starting at the largest scale, so
that earlier failures are exterior to the volume where we apply
gluing.

\begin{lemma}\label{frpro:uniform}
For every integer \(s\ge0\) and \(0<\tau<1\) there is \(r_0>2s\)
such that for all integers \(r\ge r_0\), all finite \(V\supset S_r\)
and all partitions \(\xi\) of \(V\),
\[
 \phi_V^\xi\bigl(\cU_V(0;s,r)\bigr)\ge1-\tau .
\]
\end{lemma}

\begin{proof}
We use a bound for jumps over a square. For any integer \(h\ge1\),
any finite \(V\supset S_h\) and any partition \(\xi\),
\begin{equation}\label{frpro:jump}
 \phi_V^\xi\bigl(\exists\text{ open edge from }S_{h/2}
                     \text{ to }V\setminus S_h\bigr)
 \le C(h+1)^2 e^{-ch}.
\end{equation}
Indeed the length must exceed \(h/2\). For each starting vertex
sum \(p_e\le\beta J_e\) over the \(8k\) displacements of length
\(k\) for all integers \(k>h/2\), using (E) and equivalence of norms.

Put \(\zeta=\tau/(4|S_s|)\). With the constants of \eqref{eq:glue}
choose \(\alpha\ge1\) and then \(0<\varepsilon<1\) so that
\[
 Ce^C\alpha^{-1/2}\le\zeta/3,\qquad
 (1+e^{C\alpha})\varepsilon\le\zeta/3 .
\]
Take \(u\) and the sequence of scales from Lemma~\ref{frpro:ring}.
For each seed \(b\) of this radius we will test whether all its
positive-weight internal edges are open. By the successive lower
bounds in \eqref{eq:R}, under any conditioning off \(E(b)\) the
probability of success is at least
\[
 \kappa=\prod_{\substack{e\in E(S_u)\\ w_e>0}}\pi_e>0 .
\]
Zero-weight edges stay closed. Success connects the seed, since
(E) forces both axial unit interactions to be positive. For either
unit displacement the coordinate box contains just the two endpoints.
Choose a finite number \(N\) of tests with \((1-\kappa)^N\le\tau/4\).

Set \(R_0=s\). Choose \(n_1<\cdots<n_N\) successively from the
sequence, with \(n_i>R_{i-1}+1\), and put
\[
 R_i=8g n_i^3,\qquad T_i=S_{R_i},\qquad
 Q_i=[-R_i/2,R_i/2]^2 .
\]
Write \(b_i,\Delta_i,\cO_i\) for the seed, union of rectangles
on the lattice and ring event at \(n_i\).
Require in addition
\begin{equation}\label{frpro:scales}
 C|T_i|^2e^{-cn_i}\le\zeta/3,\qquad
 \phi_V^\xi(H_i)\le\tau/(4N),
\end{equation}
where \(H_i\) is the existence of an open edge from
\(Q_i\cap\Z^2\) to \(V\setminus T_i\). The first bound uses the
constants of \eqref{eq:glue} and is possible since
\(|T_i|^2=O(n_i^{12})\). The second holds uniformly in all
\(V\supset T_i\) and \(\xi\) for large \(n_i\) by
\eqref{frpro:jump}. Finally take \(r_0\ge 2R_N+2\) so large that
\eqref{frpro:jump} with \(h=r\) costs at most \(\tau/4\) for every
\(r\ge r_0\).

Fix \(r,V,\xi\) as in the statement and write \(P=\phi_V^\xi\).
Let \(F_i\) denote success at \(b_i\) and let
\[
 \cE_i=F_i\cap\bigcap_{j>i}F_j^c .
\]
These are the disjoint events of first success in decreasing order.
By \eqref{frpro:annulus},
\[
 \Delta_i\subset\{v:4n_i<|v|\le R_i/4\}.
\]
Thus \(b_j\) lies entirely outside \(T_i\) for \(j>i\).
In particular the seed edge sets are disjoint, and successive
conditioning bounds the probability of no success by
\((1-\kappa)^N\le\tau/4\).

Consider \(\cE_i\) of positive probability. Expose all edges of
\(V\) off \(E(T_i)\). This determines every earlier failure.
Before imposing \(F_i\), the remaining law is ordinary FK on
\(T_i\) with the partition induced by \(\xi\) and the exposed
edges. After imposing \(F_i\), the marginal on
\(E(T_i)\setminus E(b_i)\) agrees with that of an ordinary FK law
on \(T_i\) in which the vertices of \(b_i\) are additionally
identified. Indeed, the prescribed internal edges connect \(b_i\)
and have fixed weight. In the law with the extra identification,
all internal edges are loops for the component count, and summing
over them contributes the constant
\(\prod_{e\in E(b_i)}(1+w_e)\). The two constants cancel in the
respective normalizations. This argument also covers exterior
classes that already meet \(b_i\). We keep every vertex at its
original position and use only actual edges in paths.

For each \(x\in S_s\) apply Proposition~\ref{pr:glue} in the law
with this extra identification, taking
\[
 \begin{gathered}
 D=T_i,\quad D_A=\Delta_i,\quad A_0=b_i,\quad B_1=\{x\},\\
 \cR=Q_i,\quad D_B=(Q_i\cap\Z^2)\setminus b_i,\quad
 I=\partial Q_i,\quad \rho=n_i .
 \end{gathered}
\]
The distances from \(\Delta_i\) to \(x\) and to \(\partial Q_i\)
are at least \(4n_i-s\) and \(R_i/4\), respectively, both at
least \(n_i\). The \(n_i\)-neighborhoods of \(\Delta_i\) and
\(D_B\) on the lattice lie in \(T_i\), since \(R_i/2+n_i\le R_i\).
Thus we may allow all final edge lengths and use \(M=1\) in
\eqref{eq:glue}.

For these data \(\cO_i\subset\cA\). The winding number of the walk
is constant and nonzero throughout \([-4n_i,4n_i]^2\), which
contains \(x\), and vanishes outside \(Q_i\) since the walk stays
within radius \(R_i/4\). Every \(B\)-path polygon, open or not, joins
points with these different winding numbers. Local constancy off
the walk forces an intersection with the segment of an edge in
\(\cK\) or with an allowed segment from an exit vertex to the seed
center.

The events \(\cA,\cB\) use no edge internal to \(b_i\). Neither
does the event that \(x\) connects to \(b_i\) in \(T_i\), by
stopping at the first visit. Hence for all these tests we may use
the equality of marginals just proved. Lemma~\ref{frpro:ring}
bounds the probability of \(\cA^c\) by \(\varepsilon\) for every
induced partition with the extra identification. Applying
\eqref{eq:glue} on \(\cA\) and averaging over the exposed edges
under \(\cE_i\) gives
\begin{align}
 &P\bigl(\cB\cap\{x\nconn b_i\text{ in }T_i\}\mid\cE_i\bigr)
 \nonumber\\
 &\qquad\le (1+e^{C\alpha})\varepsilon
       +Ce^C\alpha^{-1/2}+C|T_i|^2e^{-cn_i}
 \le\zeta .\label{frpro:selected}
\end{align}

Discard \(\bigcup_i H_i\) at \emph{unconditional} cost at most
\(\tau/4\) by \eqref{frpro:scales}, since an exposure can determine
such jumps. On \(\cE_i\) consider an open path in \(S_r\) from
\(x\in S_s\) to \(S_r\setminus S_{r/2}\). It leaves \(Q_i\).
Off \(H_i\) its initial portion through the first exit lies in
\(T_i\). If \(x\) is disconnected from \(b_i\) there, this portion
avoids \(b_i\) and is an open \(B\)-path. By \eqref{frpro:selected}
the total cost of this exception is at most
\[
 \sum_{i:P(\cE_i)>0} P(\cE_i)|S_s|\zeta\le\tau/4 .
\]
Thus all such \(x\) connect to the same \(b_i\) inside
\(T_i\subset S_r\). On \(F_i\) the seed is physically connected,
so the first clause of \(\cU_V(0;s,r)\) holds. Together with the
cost of no success, the discarded jumps and this last exception
cost at most \(3\tau/4\). The second clause fails with probability
at most \(\tau/4\) by the choice of \(r_0\).
\end{proof}

\subsection{From conditional bounds to site percolation}

Blocks that are far apart still interact. We will control the chance
that one block fails given the outcomes for blocks disjoint from it.
The following finite comparison suffices.

\begin{lemma}\label{frpro:thin}
Let \(I_v\in\{0,1\}\) be indexed by the vertices of a finite graph
of maximum degree at most \(d\). Write \(R_v\) for all vertices
other than \(v\) that are not adjacent to \(v\). Suppose
\[
 \Pp(I_v=0\mid (I_w)_{w\in R_v})\le p
 \quad\text{almost surely for every }v.
\]
If \(0<t\le1/3\) and \(p\le t^{d+1}\), the field dominates
independent Bernoulli variables of parameter \((1-t)^2\).
\end{lemma}

\begin{proof}
Let \(Z_v\) be independent Bernoulli variables of parameter \(1-t\),
independent of the field, and set \(Y_v=I_vZ_v\). Thinning ensures
that a zero has conditional probability at least \(t\) even at a
neighbor. We prove by induction on \(|A|\) that
\[
 \Pp(I_v=0\mid Y_A=y)\le t
\]
for every \(v\notin A\) and every pattern \(y\) of positive
probability. Split \(A\) into \(R=A\cap R_v\) and \(H=A\setminus R\).
Averaging the hypothesis and using independence of the thinning
variables gives
\[
 \Pp(I_v=0,Y_A=y)\le \Pp(I_v=0,Y_R=y_R)
                  \le p\,\Pp(Y_R=y_R).
\]
This proves the claim if \(H\) is empty, including the base case.
Otherwise specify \(Y_R\) first and then the entries in \(H\)
one by one. At each step the induction hypothesis for the vertex
being specified and its fresh \(Z\) give conditional probability
at least \((1-t)^2\ge t\) for a one and at least \(t\) for a zero.
Hence \(\Pp(Y_A=y)\ge t^{|H|}\Pp(Y_R=y_R)\).
Division gives the bound \(p/t^{|H|}\le t\).

Now sample \(Y\) sequentially in any order. The conditional chance
of a one is always at least \((1-t)^2\), so using fresh uniform
variables for these tests and for tests at the fixed threshold
\((1-t)^2\) gives the desired comparison for \(Y\). It follows for
\(I\) since \(I\ge Y\) in the thinning construction.
\end{proof}

\begin{lemma}\label{frpro:cycles}
For independent site percolation of density \(\lambda\) on
\(\Z^2\), the probability that the origin has no infinite occupied
nearest-neighbor path is at most
\[
 1-\lambda+\sum_{k\ge4}2k\,3^{k-1}2^k(1-\lambda)^{k/4}.
\]
In particular this probability tends to zero as \(\lambda\uparrow1\).
\end{lemma}

\begin{proof}
The first term accounts for a vacant origin. If the origin is
occupied and has no infinite occupied path, its occupied cluster
is finite by local finiteness. Take the nearest-neighbor edges with
exactly one endpoint in this cluster. Their dual edges form a
finite graph of even degrees, since membership changes an
even number of times around each unit face. Split its edges into
simple cycles by following unused edges to a repeated vertex,
removing the resulting cycle and continuing. The positive horizontal
ray from the origin crosses an odd number of these dual edges, as
it starts in the cluster and eventually stays outside. It meets no
dual vertex. Some cycle therefore crosses it an odd number of
times and surrounds the origin.

A surrounding dual cycle of length \(k\) crosses both horizontal
rays, so its positive crossing can be chosen among at most \(k\)
edges, with abscissae \(1/2,3/2,\ldots,k-1/2\). Indeed even its
full horizontal span is at most \(k\). Starting at such an edge
in either orientation leaves at most three choices at each
subsequent step. This gives at most \(2k\,3^{k-1}\) cycles.
Each of the \(k\) crossed primal edges has a vacant endpoint.
There are at most \(2^k\) assignments of such endpoints, each
requiring at least \(k/4\) distinct vacant sites since a site is
incident to at most four edges. Independence and a union bound
give the series, which tends to zero since \(6(1-\lambda)^{1/4}\)
tends to zero.
\end{proof}

\subsection{Fixing the blocks and cutting off the interaction}

\begin{proof}[Proof of Theorem~\ref{th:trunc}]
Use indices \(v=(i,j)\in\Z^2\), anchors \(z=(iX,jY)\) and blocks
\[
 B_z=z+\bigl(([-8X,8X]\times[-2C_5Y,2C_5Y])\cap\Z^2\bigr).
\]
The scale \(n\) determining \(X,Y\) will be fixed below. The graph
for Lemma~\ref{frpro:thin} joins distinct indices when
\[
 |i-i'|\le16,\qquad |j-j'|\le4C_5 .
\]
These are precisely the intersecting pairs of blocks, including
contacts along a face or at a corner. The degree
\(d=33(8C_5+1)-1\) is independent of \(n\). We use nearest-neighbor
steps on the index lattice to build paths.

By Lemma~\ref{frpro:cycles} choose \(0<t\le1/3\) so that independent
sites of density \((1-t)^2\) give an infinite occupied path from
the origin with probability \(\nu>0\). Fix \(0<\delta<1/4\)
with \(4\delta\le t^{d+1}\). Proposition~\ref{pr:two} at error
\(\delta\) supplies a seed radius \(a\) and infinitely many \(n\).
Apply Lemma~\ref{frpro:uniform} at \(s=a,\ \tau=\delta\) and fix
one \(r\ge r_0\). The ring scales in that lemma need not belong
to the sequence for \(a\). Now take one \(n\) from the
sequence for \(a\) so large that \(X,Y>r+2a\). In particular
\(S_r(z)\subset B_z\) at every anchor.

Call \(v\) good, and set \(I_v=1\), if all three events
\[
 \cJ_{z+D,a}(z,z+(X,0)),\qquad
 \cJ_{z+D,a}(z,z+(0,Y)),\qquad
 \cU_{B_z}(z;a,r)
\]
occur. Otherwise set \(I_v=0\). These tests use only \(E(B_z)\).
At \(\beta\) under every partition on \(B_z\), the first two
failures cost at most \(\delta\) each by comparison for increasing
events with the free law on \(z+D\). The third costs at most
\(\delta\) by Lemma~\ref{frpro:uniform} and translation. Thus
the probability that \(v\) is bad is at most \(3\delta\).

Keep the entire test fixed, including \(m(a)\) in the definition of
\(\cJ\). For each partition the probability of failure is continuous in
the parameter, being a ratio of finite sums of configuration
weights with positive denominator. One may sum just over subsets
of the positive-weight edges. There are finitely many partitions
of \(B_0\), and the other blocks are translates. Hence at some
common \(0<\beta'<\beta\) the probability of failure is at most \(4\delta\)
for every partition on every block.

Choose the finite cutoff
\[
 L=\operatorname{diam}(B_0)=\max\{16X,4C_5Y\}.
\]
Replacing \(J\) by \(J_L\) at \(\beta'\) preserves every weight
on every \(E(B_z)\). To see how the bound transfers, take a finite
set of indices \(A\) and a finite free volume \(V\) containing
their blocks, now with interaction \(J_L\) and parameter \(\beta'\).
Write \(P_V\) for this law. For \(v\in A\) expose all edges off
\(E(B_z)\) in \(V\). The remaining law on \(B_z\) has exactly
the weights just considered, with a partition determined by the
exposed edges. The conditional probability of failure is at most \(4\delta\).
For any event \(H\) specifying a pattern of the indicators at
nonneighbors of \(v\) in \(A\), the exposure determines \(H\)
by disjointness of the blocks. Consequently
\begin{equation}\label{frpro:cylinder}
 P_V(\{I_v=0\}\cap H)\le 4\delta\,P_V(H).
\end{equation}
With \(A\), the blocks, \(\beta'\) and \(L\) fixed, both events
in \eqref{frpro:cylinder} are cylinders. Exhaust the lattice by
\(V\) and then divide for patterns of positive limiting probability.
This gives the hypothesis of Lemma~\ref{frpro:thin} with
\(p=4\delta\) in the free limit for \(J_L\). The argument allows
the exterior partition to change when the interaction is truncated.

In each finite square of indices centered at \(0\), the probability
of a nearest-neighbor path of good sites inside the square from
\(0\) to its boundary is thus at least \(\nu\). As the radius
increases these events decrease, and their intersection gives an
infinite self-avoiding good path. Indeed, among arbitrarily long
simple paths one can successively choose a next step admitting
arbitrarily long continuations, by local finiteness. This event
has probability at least \(\nu\).

For consecutive good indices take the connection supplied by the
endpoint with the smaller varying coordinate. Writing \(z_*\) for
its anchor, the entire rectangle \(z_*+D\) lies in both endpoint
blocks, since relative to either
anchor its horizontal and vertical extents are bounded by \(5X\)
and \((C_5+1)Y\), respectively. At each anchor the opposite seed
is outside the \(r\)-square. Thus each incident path, followed
from the anchor's seed, must visit the annulus between radii \(r/2\)
and \(r\) before exiting the square, by the second clause of
\(\cU_{B_z}(z;a,r)\) at that anchor. The first clause joins the
incident paths inside \(S_r(z)\). All these connections use actual
open edges. A single cluster therefore meets \(S_a\) and seed
squares at unbounded distances. By a union bound and translation
invariance of the free limit,
\[
 0<\nu\le |S_a|\,\theta^0(\beta';J_L).
\]
This proves the assertion.
\end{proof}
\section{Directed chains in a strip}\label{se:strip}

For a summable radial prefactor the renewal sum along the rounded
segment in Lemma~\ref{le:renewal} may be too small. We gain more
choices by allowing transverse displacements. Our starting points
are the path construction of Aoun--Ioffe--Ott--Velenik and the
tilted sums in the saturation criterion of Aoun--Ott--Velenik
\cite{AIOV,AOV}. We give the argument for prescribed endpoints,
allowing both to lie on the boundary of the rectangle.

We replace \textup{(E)} by the following assumptions.
\begin{description}
\item[(P)] Let \(1\le q<2\) and let \(J\) be symmetric and
translation invariant, with \(J(0)=0\). For some norm \(\|\cdot\|\)
on \(\R^2\), constants \(a,A>0\) and \(p>1\),
\[
 a(1+|v|)^{-p}e^{-\|v\|}\le J(v)\le
 A(1+|v|)^{-p}e^{-\|v\|}
 \qquad (v\in\Z^2\setminus\{0\}).
\]
\item[(T)] For every supporting vector \(t\in\R^2\),
\[
 \sum_{v\in\Z^2\setminus\{0\}}J(v)e^{t\cdot v}=\infty .
\]
Here \(t\) is supporting if \(t\cdot v\le\|v\|\) for all \(v\in\R^2\)
with equality for some nonzero real vector \(v\).
\end{description}

Fix \(0<\beta_-\le\beta_+<\infty\) and \(\lambda>0\).
As before, each step \(v\) of a chain \(c\) contributes a factor
\(\lambda w(v)=\lambda(e^{\beta J(v)}-1)\) to \(\Lambda_\lambda(c)\).
Use any ordering and signs of the two coordinate axes, expressing
\(J\) and the norm in these coordinates as well. We seek the following
bound, uniform for \(\beta\in[\beta_-,\beta_+]\).
\begin{description}
\item[(D)] There are an integer \(B\ge1\), \(0<h\le1\) and
\(0<\eta\le1/4\) such that in every such frame, for all lattice
points \(x,y\) with
\[
 y-x=(m,d),\qquad m\ge1,\quad |d|\le2m,
\]
and every rectangle \(\cR\) containing them whose projection on the
second axis has length at least \(B\), we have
\[
 \sum_c\Lambda_\lambda(c)\ \ge\ h e^{-(1-2\eta)\|y-x\|}.
\]
The sum runs over chains from \(x\) to \(y\) in \(\cR\) whose first
coordinate increases strictly and whose vertices are within distance
\(B\) of \([x,y]\) in the maximum norm. We also allow \(\cR=\R^2\)
and use the empty chain of weight one for \(x=y\).
\end{description}

\begin{lemma}\label{le:directed}
Under \textup{(P)} and \textup{(T)}, \textup{(D)} holds for every
\(\lambda>0\). The constants may depend on \(\lambda\),
\([\beta_-,\beta_+]\), the norm and the constants in \textup{(P)}.
One may further
restrict the sum to chains with all step lengths bounded by a constant
depending only on these data.
If the norm is \(C^{1,1}\) off the origin and \(1<p\le3/2\),
then \textup{(P)} implies \textup{(T)}.
\end{lemma}

\begin{proof}
We first check the smooth case. Given a supporting \(t\), choose
the first axis along a coordinate of largest absolute value of a
contact vector, with sign chosen to make this coordinate positive.
After rescaling, the contact vector is \((1,s)\) with \(|s|\le1\).
Write \(f(r)=\|(1,r)\|\). The line \(t_1+t_2r\) touches \(f\)
from below at \(s\), so \(t_2=f'(s)\). For \(j\ge1\) and
\(|k-sj|\le\sqrt j\), Taylor's estimate on \([-2,2]\) gives
\[
 0\le\|(j,k)\|-t\cdot(j,k)
 =j\bigl(f(k/j)-f(s)-f'(s)(k/j-s)\bigr)
 \le C(k-sj)^2/j\le C .
\]
There are at least \(\sqrt j\) such integers \(k\), all with
\(|k|\le2j\). By \textup{(P)} their contribution to the tilted sum
is at least \(c j^{1/2-p}\). The sum over \(j\) diverges, including
at \(p=3/2\).

We now assume only \textup{(P)} and \textup{(T)}. We work in one
signed coordinate frame and keep \(f(s)=\|(1,s)\|\). We first make
a finite set of directed steps carry large tilted weight. A second
tilt centers the transverse displacement so that we can correct each
block of steps to end at a prescribed site. Repeating these blocks
will give a strip of fixed width.

\medskip\noindent\emph{Truncating the tilted sum.}
For \(v\ne0\) put
\[
 K(v)=\lambda\beta_- a(1+|v|)^{-p} e^{-\|v\|}
 \le \lambda w(v).
\]
By the upper bound in \textup{(P)}, \textup{(T)} also holds with
\(K\) in place of \(J\). We allow \(|s|\le4\) to leave room to move
the endpoints away from the sides of the rectangle. For \(r\in\R\)
put
\[
 F_L(s,r)=\sum_{j=1}^L\ \sum_{|k|\le5j}
 K(j,k)\exp\{jf(s)+r(k-sj)\}.
\]
We claim that \(F_L(s,r)\to\infty\) for each such \(s,r\).
The exponent is \(t\cdot(j,k)\) for \(t=(f(s)-rs,r)\), with equality
\(t\cdot(1,s)=\|(1,s)\|\).

If \(t\cdot v>\|v\|\) for some \(v\), convexity gives the same strict
inequality on the open segment from \((1,s)\) to \(v\). By homogeneity
and continuity there is an interval of positive length in \((-5,5)\)
on which \(t\cdot(1,u)-f(u)\ge\epsilon\) for some \(\epsilon>0\).
Taking \(k/j\) in that interval yields exponential growth in \(j\).

Suppose then that \(t\) supports the norm. If the ray through
\((1,s)\) is the only contact ray, compactness on the maximum norm
unit sphere gives \(\|v\|-t\cdot v\ge c|v|\) outside the cone
\(v_1>0,\ |v_2|<5v_1\). The sum outside is finite, so \textup{(T)}
forces divergence in the cone. A second contact ray cannot be
opposite to the first. By convexity the segment from \((1,s)\)
to a nonzero contact point on that ray consists of contact points.
Its part near \((1,s)\) therefore gives an
interval of slopes of positive length in \((-5,5)\) with
\(t\cdot(1,u)=f(u)\). Hence the \(j\)-th row contributes at least
\(c j(1+j)^{-p}\) for all large \(j\). The entire shell \(|v|=j\)
has \(8j\) sites and contributes at most \(Cj(1+j)^{-p}\) to the
tilted sum in \textup{(T)}. Thus \(\sum_j j(1+j)^{-p}=\infty\),
proving the claim in this case too.

The terms \((1,\pm5)\) give \(F_1(s,r)\ge c e^{|r|}\) uniformly
in \(s\), so \(F_1>4\) for \(|r|\) large. The increasing open sets
\(\{F_L>4\}\) cover the remaining compact range. Thus a single \(L\)
gives \(F_L(s,r)>4\) everywhere. For each \(s\) take a minimizer
\(r_s\) in \(r\). It exists by the same bound at infinity, and
\(|r_s|\le C\) uniformly since \(F_L(s,r_s)\le F_L(s,0)\).

\medskip\noindent\emph{A block with a prescribed endpoint.}
Normalize the summands of \(F_L(s,r_s)\) to obtain a probability
law on steps \((j,k)\). Differentiation in \(r\) shows that \(k-sj\)
has mean zero, and its absolute value is at most \(9L\).
Let \((U,V)\) be the sum of \(n\) independent steps with this
auxiliary law. Chebyshev's inequality gives
\(\Pp(|V-sU|\le18L\sqrt n)\ge3/4\).
Since \(n\le U\le nL\), there is an integer \(j_*\) such that
\[
 \Pp(U=j_*,\ |V-sj_*|\le18L\sqrt n)\ge(2nL)^{-1}.
\]
For a sequence of steps in this event the product of the tilting
factors is at most \(\exp\{j_* f(s)+18L|r_s|\sqrt n\}\).
Consequently the sum of the products of \(K\) over these sequences
is at least
\[
 \frac{4^n}{2nL}\exp\{-j_* f(s)-C\sqrt n\}.
\]

Put \(\ell_s=j_*+1\). To reach any prescribed \((\ell_s,b')\)
with \(b'\in\Z\) and \(|b'-s\ell_s|\le1\), append the step
\((1,b'-V)\). Its length is at most \(5+18L\sqrt n\), so its
\(K\)-weight is at least \(\exp\{-C(1+\sqrt n)\}\). Distinct
sequences remain distinct. We can therefore fix \(n\) large enough,
uniformly in \(s\), that these chains have total weight at least
\(2e^{-\ell_s f(s)}\). Before the last step the vertical deviation
from the line of slope \(s\) through the starting point is at most
\(9nL\), by adding the individual deviations. At the end it is at
most one.

\medskip\noindent\emph{Concatenation.}
Consider a segment between lattice points with first displacement
\(m'>0\) and slope \(|s|\le4\). Place \(\lfloor m'/\ell_s\rfloor\)
successive blocks along it, rounding the heights of the segment at
the block endpoints to the nearest integer, with ties rounded up.
The two rounding errors change each height increment by at most one.
Complete any positive remainder with a single step to the endpoint.
Its length is at most \(4nL+1\), so its weight is bounded below by a
positive constant. Every chain visits each prescribed joining column
exactly once, so the choices can be recovered from the concatenation.
The sum of weights is at least
\[
 c e^{-m'f(s)}2^{\lfloor m'/\ell_s\rfloor}
 \ \ge\ \tfrac c2 e^{-m'f(s)+\tau m'},
 \qquad \tau=\frac{\log 2}{nL+1}.
\]
Every vertex is within vertical distance \(H=9nL+1\) of the segment,
including the rounding error at the start of each block.

\medskip\noindent\emph{Keeping the chains in the rectangle.}
Take \(B=2H\). For \(m\ge4\), move \(x\) one column to the right
and \(y\) one column to the left. If the transverse interval of
\(\cR\) is \([l,u]\), project both heights onto \([l+H,u-H]\),
which is nonempty. In the plane leave the heights unchanged.
Call the new points \(x',y'\). Projection cannot increase the
difference of the heights, so the new slope has absolute value at
most \(2m/(m-2)\le4\). The preceding construction with \(m'=m-2\)
stays inside \(\cR\). Join \(x\) to \(x'\) and \(y'\) to \(y\)
by single steps. Each advances one column and has length at most
\(H\), hence weight bounded below uniformly. At equal affine
parameters the original and the new segments are at distance at
most \(H\), giving the required bound \(B\).

Choose \(b\) with \(\|v\|\le b|v|\) for all \(v\).
Since \(\|y'-x'\|\le\|y-x\|+2bH\), the resulting sum is at least
\(c e^{-\|y-x\|+\tau m}\). Now \(\|y-x\|\le2bm\), so we may take
\(0<\eta\le1/4\) with \(2\eta\le\tau/(2b)\).
This gives \textup{(D)} for \(m\ge4\) with \(h=\min(c,1)\).
For \(1\le m<4\) the single step suffices after decreasing \(h\),
by positivity on the finitely many possible displacements.
All step lengths are bounded in terms of the fixed data.
Taking the largest width and step bound and the smallest \(h,\eta\)
over the finitely many frames proves \textup{(D)}.
\end{proof}
\section{Gluing and truncation with directed chains}\label{se:apply}

\begin{theorem}\label{th:strip}
Let \(1\le q<2\). Suppose that the symmetric translation-invariant
coupling \(J\) on \(\Z^2\), with \(J(0)=0\), satisfies \textup{(P)}
with \(p>1\) and \textup{(T)} of Section~\ref{se:strip}.
Then all the conclusions of Theorem~\ref{th:main} hold.
For every \(\beta>0\) with \(\theta^1(\beta;J)>0\) there are
\(0<\beta'<\beta\) and \(L<\infty\) such that
\(\theta^0(\beta';J_L)>0\). At \(\beta_c(J)\) the free and wired
measures coincide and have no infinite cluster, and
\(\beta_c(J_L)\downarrow\beta_c(J)\) as \(L\to\infty\).
\end{theorem}

A chain in (D) may leave the coordinate box of its endpoints.
This matters most when replacing an edge by two chains through a
marked point. Their strips can overlap. We shall choose the marks
so that both chains advance strictly in the \emph{same} coordinate.
They then have just the marked vertex in common. The space for the
strips will come from the ambient rectangle.

Fix \(\beta>0\) and put \(\lambda=\lambda_0=(8q e^{\varsigma})^{-1}\)
as in the introduction. By Lemma~\ref{le:directed}, (P) and the
divergence of \(\sum_{v\ne0}J(v)e^{t\cdot v}\) for every supporting
\(t\) in (T) give (D) at this \(\lambda\). Fix its width \(B\),
\(0<h\le1\) and \(0<\eta\le1/4\)
before choosing any geometric scales. Write \(\delta_0=1-2\eta\).
Thus in any signed coordinate frame, for displacement \((r,d)\)
with \(r\ge1\) and \(|d|\le2r\), we may use chains increasing
strictly in the first coordinate, within distance \(B\) of the
segment and inside any containing rectangle of transverse side
length at least \(B\). Their total \(\Lambda_\lambda\)-weight is
at least \(h e^{-\delta_0\|(r,d)\|}\), with the norm expressed in
that frame. We use the empty chain for coincident endpoints.
Choose \(a_-,b>0\) with \(a_-|v|\le\|v\|\le b|v|\).
By (P) and \(w\le\beta e^{\beta\sup J}J\) we have
\(w(v)\le b_*e^{-\|v\|}\) for some \(b_*<\infty\), and
\(\min_{i=1,2} w(e_i)>0\).

\begin{lemma}\label{fapply:wide}
Under these assumptions, Propositions~\ref{pr:glue}
and~\ref{pr:exit} hold whenever both side lengths of \(\cR\)
are at least \(B\). The constants are uniform in the finite data
and the partition of \(D\).
\end{lemma}

\begin{proof}
Use the finite laws of Section~\ref{se:set}, with the partition
fixed and all paths and degrees tested before identification.
We give the changes to Sections~\ref{se:exit} and~\ref{se:glue}
without using the narrow-chain bound in (E).

\paragraph{Exits.}
In Section~\ref{se:exit} keep \(X,\cN,\Gamma(X)\) and the marked
outward edges unchanged. In particular \eqref{fxpro:reduction}
still follows by conditioning off each candidate long edge.
For \(x\in X\) and a marked edge \(v(v+\nu)\), take \(H(x,v)\)
to be the sum in (D) inside \(\cR\), choosing a coordinate of
largest displacement from \(x\) to \(v\) as the first, with sign
chosen for forward motion. Fix ties deterministically and put
\(H(x,x)=1\). Then \(H(x,v)\ge h e^{-\delta_0\|v-x\|}\).

For a long candidate \(xy\), round its actual exit point on a
chosen side to \(v\) on that side as in Section~\ref{se:exit}.
Even at a corner or an immediate exit, the rounding error is at most
\(1/2\), so \(v\in I^+\) and \(\|v-x\|\le\|y-x\|+b/2\).
For fixed \(x,v,\nu\) we obtain
\[
 \sum_{y\in A_{x,v,\nu}}w(y-x)
 \le C e^{-\delta_0\|v-x\|}e^{-\eta a_- M}
              \sum_{y\in\Z^2}e^{-\eta\|y-x\|}
 \le C e^{-\eta a_- M} H(x,v)\lambda w(\nu).
\]
The marked step ends outside \(\cR\) in the collar, so appending
it keeps the chain simple. Cut at the last visit to \(X\).
The retained chain determines the marked edge and the end of the
discarded prefix. Summing all walks ending there costs at most
\((1-\lambda\varsigma)^{-1}\), including the empty prefix.
This gives \eqref{fxpro:comparison} with the new constants.
The recovery argument works for every chain in \(\Gamma(X)\).
In the image, trace the unique reachable unit exit through \(I^+\)
backwards. Each new inner vertex has degree two, so the length
determines where to stop. Hence \eqref{eq:R} gives the same bound
\[
 \E_P[\1_{\cN}Y(X)]\le
 \sum_{j\ge0}(\lambda q)^{j+1}e^{j\varsigma}
 =\frac{\lambda q}{1-\lambda q e^{\varsigma}} .
\]
This proves the exit estimate with error \(Ce^{-cM}\).

\paragraph{Marks for gluing.}
Use the notation and independent directed labels of
Section~\ref{se:glue}. We can suppose \(\rho\ge8(B+2)\), since
increasing the constant in \(C|D|^2e^{-c\rho}\) covers smaller
\(\rho\). Keep the selection of \(\gamma\), the deletion set \(F\)
and \eqref{fgpro:delete}. On all of \(E'\), modify \(Z_0\) as follows.
Orient \(f=gg'\) along \(\gamma\). Use only nonfinal edges for which
\[
 \{v\in\Z^2:\operatorname{dist}(v,\operatorname{box}(f))\le B\}
 \subset U .
\]
In a signed frame based at \(g\), write \(g'=(r,sr)\) with
\(r=|g'-g|\), \(|s|\le1\), fixing ties once for each edge.
Keep the endpoints and the lattice points \((j,k)\) in
\(\operatorname{box}(f)\) satisfying
\[
 1\le j\le r-1,\qquad |k-sj|\le1 .
\]
Count each point once and use its first qualifying edge along
\(\gamma\). Define \(t_X,T_*\) as before with this \(Z_0\).

Every point of \(f\) admits a coordinatewise nearest rounding
among these marks. Choose a nearest integer column. At column
\(0\) or \(r\) take the corresponding endpoint, since the transverse
error is then at most \(1/2\). At an interior column round the original
transverse coordinate to a nearest integer. Its distance from \(sj\)
is at most \((1+|s|)/2\). The rounded point stays in the edge box
and in any closed integer rectangle containing the original point.

We check Lemma~\ref{fgpro:geometry} for the new marks. On \(E'\cap H\),
if an edge \(f\) of \(\gamma\) meets an edge \(ky\) of the first
set defining \(F\) with \(k\in K\) and \(|k-y|\le\rho/16\),
the intersection is within \(\rho/16\) of \(D_A\). Thus \(H\)
bounds the length of \(f\) by \(\rho/16\), and its whole box
lies within \(\rho/8\) of \(k\).
If \(f\) meets the real seed square, its box lies within
\(1/2+\rho/16\le\rho/8\) of \(D_A\). In both cases the required
lattice neighborhood lies in \(U\), since \(\rho/8+B\le\rho/2\).
An unrestricted last edge is excluded in either case by the distance
of its exit point from \(D_A\). For a bounded last edge retain the
original \(Z_1\), of size at most \(C(1+M)\).

Assign each short \(ky\) one rounded intersection \(z\).
Then \(|z-k|\le\rho/8\) and, with \(L(v)=e^{-\|v\|}\),
\[
 w_{ky}\le b_*e^b L(k-z)L(z-y).
\]
Summing over \(y\) for fixed \(k,z\) costs at most
\(C L(k-z)L_1\), irrespective of how many edges admit the mark.
Summing over \(k,z\) therefore costs at most \(C(T_*+1+M)\).
The longer pairs cost at most \(C|D|^2e^{-c\rho}\).
For the second set defining \(F\), put
\(N=|(Z_0\cup Z_1)\cap A_0|\le T_*+C(1+M)\), using
\(t_X(z)\ge1\) on \(Z_0\cap A_0\).
Every chord in the real seed square projects in a coordinate of
largest span onto an interval covered by unit intervals about
these \(N\) marks. Its length in maximum norm is at most \(N\),
and a point contact still gives \(N\ge1\). Hence the corner count
in Lemma~\ref{fgpro:geometry} applies. For \(u\le2(N+1)\) count
the whole seed if there is a contact. Otherwise each chord stays
within \(N+1\) of a corner, as does any \(x\in A_0\) whose radius
meets it. This gives \(|V|\le CN^2\), with \(V\) empty when
\(N=0\). The second set costs at most \(\varsigma |V|\), proving
the same bound on \(W\).

\paragraph{Links and detours.}
We now work on \(E'\) without conditioning on \(H\).
We replace both uses of \eqref{fgpro:box}.
First, for every \(k\) in the sum defining \(t_X(z)\) we have
\(k\in D_A\) and \(|k-z|\le\rho/8\). Apply (D) in the plane
from \(z\) to \(k\) along a coordinate of largest displacement.
All vertices are within \(\rho/8+B\) of \(k\), hence belong to
\(U\). Including the empty walk, this gives \eqref{fgpro:tx}
directly in the form
\[
 t_X(z)\le h^{-1}\sum_{k\in X\cap U} R_\lambda(z,k).
\]
The walks in \(R_\nu\) are still unrestricted walks in \(U\).
Their row, column and length bounds and \eqref{fgpro:split}
are unchanged. Lemma~\ref{fgpro:links} uses all simple links
in \(U\) and only needs \eqref{eq:R} and the same summability
bounds, with \(4\lambda\varsigma\le1/(2e)\) and
\(4\lambda q e^{\varsigma}=1/2\). It gives
\(\E[\1_{E'}Y_*]\le C\). Marks on \(\gamma\) contribute
at most \(Y_*/h\) to \(T_*\).

For \(z\in Z_0\setminus\gamma\) use its chosen \(f=gg'\).
In the frame of \(f\) the mark is in an interior column \(j\).
The two transverse spans are at most \(j+1\) and \(r-j+1\)
in absolute value. Since \(j,r-j\ge1\), both slopes are at most
two in absolute value. Use (D) in \(\cR\) from \(g\) to \(z\)
and from \(z\) to \(g'\), keeping this first coordinate for both.
Each segment is in \(\operatorname{box}(f)\), so each chain
is in \(\cR\cap U\). Strict increase makes the concatenation
simple, with a unique split at \(z\), and excludes \(f\).
Let \(\cP_z\) be the family of these concatenations. The point
\((j,sj)\) on \(f\) is within one of \(z\), so
\[
 \sum_{p\in\cP_z}\Lambda_\lambda(p)
 \ge h^2 e^{-\|z-g\|-\|g'-z\|}
 \ge h^2e^{-2b}L(g'-g)
 \ge \frac{h^2e^{-2b}}{b_*} w_f .
\]
This gives the reduction to \eqref{fgpro:marked} in
Lemma~\ref{fgpro:detours}.

The full detour \(p\) may visit both \(\gamma\) and \(A_0\).
Its first hit of \(\gamma^+\) and last preceding visit to
\(\gamma^-\) delimit \(d_0\) with interior off \(\gamma\).
Since \(U\) misses \(B_1\) and \(p\) misses the exterior terminal,
the start of \(d_0\) has a predecessor on \(\gamma\) and the
old suffix includes the last edge. The three cases of
Lemma~\ref{fgpro:detours} apply to \(d_0\), stopping at the
first hit of \(A_0\) in (iii). In (ii) the mark and detour
families and the choice of the branch are determined given
\(\omega,\gamma\), so the comparison of labels off \(\gamma\)
still has probability \(1/2\). The first return argument recovers
the retained part \(d\) on the image path \(\Gamma\) once its
placement is specified. Given \(p=p_- d p_+\) and \(z\), the
endpoints recover \(f\) and the split is unique. With
\(n=\ell(d)\), the factor \(\Lambda_\lambda(p)/w_f\) thus leaves
exactly the upper bound \eqref{fgpro:inverse},
\[
 P(\sigma)\,8^{-n}\Lambda_\lambda(p_-)\Lambda_\lambda(p_+).
\]

Both unused pieces can be summed over all walks in \(U\), including
the unused part of \(d_0\) in (iii). In (ii) the recovered branch
point gives at most \(n+1\) placements, and in (iii) there is
one. The at most \(\ell(p_-)+n+\ell(p_+)+1\) choices of \(z\)
cost at most \((n+1)A_\lambda^2+2A_\lambda\mu_\lambda\) in
summed walk weights per placement, and \(t_X(z)\le L_1\).
In (i) the image remains in \(E'\) with \(X\) unchanged.
Indeed \(d_0\) avoids \(X\), so no inserted edge meets \(X\)
and no old open edge at \(X\) is deleted.
A mark on \(d\) has at most \(n+1\) placements for given \(n\),
giving at most \((n+1)A_\lambda^2Y_*(\sigma)/h\) after summation
with \(t_X(z)\). For a mark strictly before or after \(d\), fix
the start or end \(v\) of \(d\), respectively. This determines
the placement. Splitting the unused piece at \(z\) leaves
\[
 A_\lambda^2\sum_{z\in U}R_\lambda(v,z)t_X(z)
 \le \frac{A_\lambda^2}{h}\sum_{k\in X\cap U}R_{2\lambda}(v,k)
\]
by symmetry and \eqref{fgpro:split}. Summing over \(v\in\Gamma\cap U\)
costs at most \(A_\lambda^2Y_*(\sigma)/h\) for each end.
Thus the inverse sum converges by Lemma~\ref{fgpro:links}
and \(\sum_{n\ge1}(n+1)^2 8^{-n}<\infty\), including integration
over labels. This proves \(\E[\1_{E'}T_*]\le C\).
Now the bound on \(W\), Markov's inequality and
\eqref{fgpro:delete} give \eqref{eq:glue} as in
Section~\ref{se:glue}, since \eqref{eq:R} and the exponential
upper bound give \(P(H^c)\le C|D|^2e^{-c\rho}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:strip}]
Suppose \(\theta^1(\beta;J)>0\). We check where the finite
comparisons are needed in the proof of Theorem~\ref{th:trunc}.

\paragraph{Two displacements.}
In Section~\ref{se:two}, (P) gives \eqref{ftpro:tail} by summing
over the \(8j\) displacements of length \(j\). It gives the finite
first moment used in \eqref{ftpro:width} and positive axial weights
for the paths in Lemma~\ref{ftpro:collision}. Thus the proof of
Lemma~\ref{le:uniq} supplies the same choice of \(m(u),m'(u)\)
for use throughout the construction. The comparison of free and
wired densities in \cite[Theorem~1]{FW} applies to this summable
connected interaction. The finite inequalities
\eqref{ftpro:separation} and \eqref{ftpro:wiring} apply also at
\(q=1\) by the finite-volume continuity argument there.

There are two applications of the pair of estimates in
Lemma~\ref{fapply:wide}, both under the free law with \(\rho=n/8\).
Take \(n\ge64(B+2)\) in addition to the size requirements there.
In Lemma~\ref{ftpro:aligned} the rectangle has side lengths
\(2n\) and \(2h(n)+2n\). The translated middle interval \(I_0\)
has distance at least \(n\) from the right corners and the
enlargement \(I_G=I_0^+\) is still strictly between the two
outer exit heights by \eqref{ftpro:width}. In the proof of
Proposition~\ref{pr:two} the rectangle has side lengths \(16n\)
and \(2bY+2n\), with \(b=27648\) there. The interval \(I_0\)
again leaves margin \(n\) at both right corners. In each case the
exit estimate supplies the bounded last edge through \(I_G\)
except for its stated error. On seed disconnection such a path
witnesses \(\cB\), and the two outer arms in the first case
and the vertical string in the second still force \(\cA\).
The collars and separations are unchanged. Since \(|D|=O(n^4)\),
the errors in \eqref{ftpro:aligned-error} and \eqref{ftpro:final}
retain their form, including \(Cn^8e^{-cn/8}\).
The constants are fixed before choosing \(M,\alpha\) in each
estimate. Raising the starting index \(k_0\) after fixing \(u\)
and discarding finitely many scales in Lemma~\ref{ftpro:vertical}
therefore gives Proposition~\ref{pr:two} with \(C_5=27704\).

\paragraph{Rings and truncation.}
Lemma~\ref{frpro:ring} now follows by the same translation and
joining argument. Only the increasing ring event is transferred
from the free law to arbitrary partitions. In
Lemma~\ref{frpro:uniform}, the bound \eqref{frpro:jump} follows
from \eqref{ftpro:tail}. The probability of opening all internal
edges of a fixed seed is at least
\(\kappa=\prod_{e\in E(S_u)}\pi_e>0\) by (P) and successive
conditioning. This connects the seed physically. Fix the number
of tests using this \(\kappa\), then impose \(n_i\ge8(B+2)\)
when choosing the scales in \eqref{frpro:scales}.
The gluing rectangle \(Q_i\) is a square of side
\(R_i=8g n_i^3\), with \(\rho=n_i\) and \(I=\partial Q_i\).
Here \(D=T_i\), \(D_A=\Delta_i\), \(A_0=b_i\) and \(B_1=\{x\}\)
for \(x\in S_s\). The distances from \(\Delta_i\) to \(x\) and to
\(\partial Q_i\) are at least \(4n_i-s\) and \(R_i/4\), respectively.
Both exceed \(n_i\), and \(R_i/2+n_i\le R_i\) supplies the collar.
Thus Lemma~\ref{fapply:wide} allows every last edge length with
\(M=1\) in \eqref{eq:glue}.

On first success in decreasing order, the previous failures are
exterior to \(T_i\). After exposure off \(E(T_i)\) and success
at \(b_i\), the marginal off \(E(b_i)\) inside \(T_i\) equals that
for the induced partition with \(b_i\) additionally identified.
Indeed the prescribed internal edges and the sum over internal
edges after identification each give a constant factor that
cancels in normalization. All events in the gluing estimate
ignore these edges, stopping connections to \(b_i\) at first
entry. Thus \eqref{frpro:selected} holds uniformly, with no
division by \(\kappa\). Its volume error is \(O(n_i^{12}e^{-cn_i})\).
The jumps out of \(T_i\) are discarded unconditionally as in
Lemma~\ref{frpro:uniform}, giving its conclusion for every partition.

We can now fix the blocks \(B_z\) and all three tests in the last
part of Section~\ref{se:ring}, including the radii in the tests.
The failure bound \(3\delta\) at \(\beta\) for every partition
becomes \(4\delta\) at some common \(0<\beta'<\beta\) by continuity
for the finitely many partitions of \(B_0\). Choose
\(L=\operatorname{diam}(B_0)\) in maximum norm. Under \(J_L\)
all weights inside each block at \(\beta'\) are preserved.
Conditioning on the exterior in a containing finite free volume
therefore gives \eqref{frpro:cylinder} for every finite pattern
at nonneighbors. Pass to the free limit with the blocks, pattern,
\(\beta'\) and \(L\) fixed before conditioning on patterns of
positive limiting probability. Lemmas~\ref{frpro:thin}
and~\ref{frpro:cycles} and the joining of consecutive good blocks
then give \(\theta^0(\beta';J_L)>0\). This uses (D) only at the
original \(\beta\).

Finally \(0<\beta_c(J)<\infty\) by summability and axial positivity
as in the deduction of Theorem~\ref{th:main}. Wired percolation at
\(\beta_c(J)\) would now imply percolation below it by monotonicity.
The two critical laws agree by \cite[Corollary~2]{FW}.
Applying the implication separately at every \(\beta>\beta_c(J)\)
gives \(\beta_c(J_L)<\beta\) for some \(L\), which yields the
claimed convergence by monotonicity.
\end{proof}

\end{document}